\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.14in,textheight=9.05in,centering,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{hyperref}
\definecolor{ink}{RGB}{27,67,105}
\definecolor{ochre}{RGB}{163,67,25}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Open sets of periodic orbits in smooth Minkowski billiards},
  pdfauthor={Peiwei Wu and Qian Peng}}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathcal A}
\newcommand{\dd}{\mathrm d}
\newcommand{\id}{\mathrm{id}}
\newtheorem{theorem}{Theorem}
\numberwithin{equation}{section}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\newcommand{\II}{\mathrm{II}}
\newtheorem{lemma}{Lemma}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  \begin{minipage}{0.80\linewidth}
    \centering\LARGE\bfseries\@title\par
  \end{minipage}\par
  \vskip 1.2em
  {\large\lineskip .5em\def\and{\unskip\quad\ignorespaces}
   \begin{tabular}[t]{c}\@author\end{tabular}\par}
  \vskip .75em
  {\normalsize\@date\par}
  \end{center}\vskip -.45em}
\makeatother

\title{Open sets of periodic orbits in\\smooth Minkowski billiards}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 16, 2026; expanded December 18, 2026}

\begin{document}
\maketitle

\begin{abstract}
The measure-zero conclusion of Ivrii's conjecture fails for Minkowski
billiards, even for reversible flat Finsler metrics arbitrarily close
to Euclidean in \(C^\infty\). In every dimension \(d\ge2\) a single
such norm realizes every sufficiently large integer \(q\) as the least
period on an open set of regular states. The smooth bounded convex
table may depend on \(q\). Without the closeness requirement we
realize every \(q\ge13(d-1)+4\). On one planar table
the states of least period nine occupy more than \(1/650\) of the collision area.
In contrast, for smooth norms sufficiently close to Euclidean in \(C^4\)
in the plane and \(C^3\) in higher dimensions, the third return minus
the identity has order at most three and two, respectively, at every
periodic triangle on every smooth convex table. Both orders and the
integer differentiability thresholds for these bounds are sharp.
In the plane a residual set of norms gives order at most four on all
smooth convex tables, and no smaller bound holds generically.
We also exclude positive-measure families with
rational propagation from algebraic patches in any period on positively
curved tables.
\end{abstract}

\section{Introduction}

Ivrii's two-term spectral asymptotic formula for manifolds with
boundary \cite{Ivrii} assumes that periodic billiard rays have measure
zero. Ivrii's conjecture concerns ordinary Euclidean billiards. We
ask about its dynamical conclusion when a single smooth
norm measures all the chords and the length functional determines
reflection. Even on a convex table, an arbitrarily small smooth change
of the norm can allow an entire open set of periodic states.
The nine-flight example has two curved contacts and seven flat ones.
The distinction between convexity and positive curvature also enters
the obstructions we prove. The examples do not disprove the Euclidean
conjecture or assert a spectral asymptotic for a Finsler operator.

\paragraph{Conventions.}
A table \(\Omega\subset\R^d\), \(d\ge2\), is a bounded open convex
set with \(C^\infty\) boundary. We choose the sign of the second
fundamental form \(\II\) so that it is positive on a round sphere. A norm \(F\) is reversible, smooth
off zero and strongly convex, so \(D^2(F^2/2)>0\) off zero.
We identify covectors with vectors using the Euclidean pairing. For
the dual unit body \(L=\{p:p\cdot v\le F(v)\text{ for all }v\}\),
support maximization gives
\begin{equation}\label{eq:duality}
 p=\dd F(v)\quad\Longleftrightarrow\quad
 p\in\partial L\ \text{and }v\text{ is an outward normal at }p
 \qquad(v\ne0).
\end{equation}
Stationarity at a contact \(X\) gives the law of Gutkin and
Tabachnikov \cite[Corollary~3.2]{GT},
\begin{equation}\label{eq:reflection}
 (p_{\rm in}-p_{\rm out})\cdot T=0\qquad (T\in T_X\partial\Omega).
\end{equation}
At a transverse reflection the normal line through the incident
momentum meets \(\partial L\) at exactly one other point. The jump
\(p_{\rm in}-p_{\rm out}\) points out of the table. Both flight to
the next contact and reflection there are smooth and locally invertible.

Write \(B\) for the billiard map on the outgoing section, with
coordinates \((X,p)\in\partial\Omega\times\partial L\) restricted to
inward velocities. The section has dimension \(2(d-1)\). Only
regular orbits are considered. Every flight has positive length and
ends at its first boundary hit, which must be transverse. Thus the
open flight segment contains no boundary point. Distinct flights may
cross in the interior of the table.

In local boundary coordinates
\(\xi\), the tangential momentum is \(\mu=(D_\xi X)^*p\). These
are cotangent coordinates by transversality. The chord length has
differential \(-\mu\cdot\dd\xi+\mu'\cdot\dd\xi'\) by
\eqref{eq:reflection}, so the map preserves the canonical symplectic
form and its volume. We normalize this collision measure by the volume
of the entire outgoing section.

\subsection{Existence on convex tables}

An open family of period \(q\) is a nonempty open subset of the full
section on which \(B^q=\id\) and every orbit has least period \(q\).
It also gives an open set of positive Liouville measure in the interior
unit phase space. Indeed, for short unit-speed flights of time \(\tau\),
the pullback of the canonical one-form is
\(\dd\tau+\mu\cdot\dd\xi\), by \eqref{eq:duality} and homogeneity.

\begin{theorem}[Smooth approximation]\label{thm:smooth}
For every \(d\ge2\) and every sufficiently large integer \(Q\) there
is a smooth reversible strongly convex norm \(F_Q\) on \(\R^d\) such
that for \emph{every} integer \(q\ge Q\) some smooth bounded convex
table admits an open family of period \(q\) for this same norm.
The norms can be chosen so that for each fixed \(k\ge0\)
\[
 \|F_Q|_{S^{d-1}}-1\|_{C^k}=O_{d,k}(Q^{-1/2}).
\]
In particular \(F_Q\to|\cdot|\) in \(C^\infty(S^{d-1})\). The planar
tables are simply connected.
\end{theorem}

The table may vary, and we do not obtain a uniform size for the
open sets. Transporting
frames initially restricts us to one parity of the period. To reach
the other parity we switch one coordinate twice more and close the
two resulting intervals of use separately. Once both parities are
available, we insert pairs of flat reflections without changing
the norm or the action. Different momentum patches give the
following explicit periods.

\begin{theorem}[Periods and collision area]\label{thm:examples}
\leavevmode
\begin{enumerate}
\item[(i)] In the plane a norm and a table admit an open family of
period nine and Minkowski perimeter nine. On one branch the canonical
area exceeds \(9/5000\) and the normalized area exceeds \(1/12000\).
The union of the nine disjoint branches has normalized area greater
than \(1/1300\), and including the reversed orbits gives more than
\(1/650\).
\item[(ii)] For every odd \(q\ge9\) there is a planar example of period
\(q\). The norms can be chosen to converge in \(C^2(S^1)\) to
the Euclidean norm.
\item[(iii)] For \(m=d-1\ge1\) we realize every period \(q\ge13m+4\),
as well as every \(q\ge13m-4\) with \(q\equiv m\pmod 2\).
In particular all periods from \(17\) onwards occur in the plane.
In dimension three one can also realize \(q=44\)
with reference polygon and momentum coefficients over
\(\mathbb Q(\sqrt2)\).
\end{enumerate}
\end{theorem}

The distinction is between finding periodic orbits and making an
iterate the identity on a full-dimensional open set. In the
position--momentum description one alternates two chord maps;
see also Albers, Chavez Caliz and Tabachnikov \cite[\S\S2--3]{ACT} for
the relation to symplectic billiards. For pairs of planar tables,
Albers, Lander and Westermann \cite[Theorems~1.2 and~6.1]{ALW}
give a fully periodic polygonal example and prove existence of
periodic trajectories for smooth strictly convex curves. Here we
prescribe the momenta first. Differentiating a single constant action then closes all the
flights. To keep every derivative of the perturbation small we
accumulate the required change by repeated visits to the same
momentum patches.

For comparison, a projective billiard specifies a transverse line
at each point of the wall and uses the linear involution fixing the
tangent and reversing that line. Fierobe constructed polygonal
examples with open periodic families
\cite[Proposition~3.7]{Fthesis}, \cite{Fierobe}.
Gonz\'alez \cite[Theorem~4.6]{Gonzalez} gives projective examples on
regular polygons for each period at least three. Global agreement of
a Minkowski billiard with a projective one forces an ellipsoidal dual
body under the strict convexity and \(C^1\) assumptions of Glutsyuk
and Matveev \cite[Theorem~1]{GM}. Here the local reflections must all
come from a single centrally symmetric, positively curved dual body.
In particular, they cannot be assigned independently at each wall.

\subsection{Triangles and positive curvature}

An ellipsoidal norm \(F(v)=|Cv|\) reduces to the Euclidean one by
\((X,p)\mapsto(CX,C^{-\mathsf T}p)\). For the unit momentum sphere
\eqref{eq:reflection} gives the ordinary specular law \cite{Tab}. In the Euclidean plane
Rychlik \cite{Rychlik} proved nullity for triangular
orbits on smooth positively curved tables. Wojtkowski's Jacobi field
argument \cite{Wojtkowski} relates the curvature at a fixed
contact to the angle and perimeter. Vorobets \cite{Vorobets} proved
nullity in every dimension, and Merenkov and Zharnitsky
\cite[Theorem~1.1]{MZ} proved the sharp planar Hausdorff dimension
bound one for \(C^3\) boundaries.

At a fixed point of \(B^3\) the \emph{order} is the least positive
order of a nonzero derivative of \(B^3-\id\) in a local chart,
or infinity if all vanish. It is invariant under smooth local conjugacy.
The companion preprint of Peng and Wu \cite{PW} treats finite-order
nondegeneracy for all Euclidean periods. Its Proposition~A.3 gives
the sharp upper bound two at Euclidean triangles in every dimension.
For convex tables, Sections~\ref{sec:expand}
and~\ref{sec:tilt} prove this bound and Section~\ref{sec:equilateral}
realizes equality. These arguments use no all-period theorem from
\cite{PW}. In the plane arbitrarily small perturbations of the norm
can raise the order to three.

\begin{theorem}[Uniform triangular obstruction]\label{thm:triangle}
For each \(d\ge2\) there is an \(\epsilon_d>0\) such that if
\[
 \|F|_{S^{d-1}}-1\|_{C^k}<\epsilon_d,\qquad
 (k,r)=
 \begin{cases}
 (4,3)&d=2,\\
 (3,2)&d\ge3,
 \end{cases}
\]
then every regular triangular orbit on every smooth convex table
has order at most \(r\). The three-periodic states lie in a countable
union of smooth hypersurfaces of the section. In particular they have
collision measure zero and empty interior.
Both orders \(r\) are optimal even with \(\II>0\) everywhere and
norms arbitrarily close to Euclidean in \(C^\infty\).
\end{theorem}

The \(C^4\) and \(C^3\) norms measure closeness within the class of
smooth reversible strongly convex norms. The neighborhood is
independent of all curvature, side length and
incidence bounds. Section~\ref{sec:threshold} shows that even
\(C^{k-1,\alpha}\) closeness, for any \(0<\alpha<1\), does not suffice
for the order bound. We do not claim that the same regularity is
necessary for measure zero.
In the plane the derivative of the Euclidean curvature formula
degenerates when the middle turn tends to \(\pi\). One must control
the second derivative as well, even if a different turn tends to zero.
In higher dimensions tilting the plane of the orbit supplies an
additional variation.

\begin{corollary}[Dual obstruction]\label{cor:dual}
Suppose \(\II>0\) everywhere and the table is centrally symmetric.
Translate its center to zero. If after an invertible linear change of
position its support function satisfies the bound of
Theorem~\ref{thm:triangle} in place of \(F\), the same order bound
and nullity conclusion hold for \emph{every} norm as above.
\end{corollary}

\noindent
We also obtain an obstruction for arbitrary periods. An algebraic
patch is a real open piece of the smooth locus of an irreducible
complex algebraic hypersurface defined over \(\R\).

\begin{theorem}[Rational propagation]\label{thm:rational}
In every dimension \(d\ge2\), for every norm as above and every table
with \(\II>0\) everywhere, no set of regular fixed points of
\(B^q\), \(q\ge1\), of positive collision measure has both properties:
\begin{enumerate}
\item The initial position \(X_0\) and outgoing momentum \(p_0\)
lie in algebraic patches of \(\partial\Omega\) and \(\partial L\),
respectively.
\item All positions and momenta along the orbit are rational functions
of the Cartesian coordinates of \((X_0,p_0)\), with the same formulas
throughout the set.
\end{enumerate}
\end{theorem}

Rational functions here may have arbitrary real coefficients. This
condition includes rational formulas in independent birational charts.
Two successive positions give smooth local coordinates, but the change
from \((X_0,p_0)\) to \((X_0,X_1)\) need not be birational. Even an
intersection with an algebraic wall may introduce a square root.
A single algebraic reference polygon does not imply rational propagation.

\paragraph{Plan of the proof.}
In Sections~\ref{sec:nonagon} and~\ref{sec:area} we divide the
nonagon into two chains. Their last chords are forced by the two
derivatives of a constant action. The same derivatives give all
dependencies in a linear system for positions in higher dimensions
(Section~\ref{sec:assembly}). Sections~\ref{sec:bend} and~\ref{sec:bounded}
use short spatial turns to change the transverse frame without losing
convexity. For Theorem~\ref{thm:smooth} we return repeatedly to a
fixed collection of momentum patches. Sections~\ref{sec:geometry}
and~\ref{sec:approx} separate the visits on the table and compute
their total action.

The obstruction proofs can be read independently of these constructions.
Sections~\ref{sec:jets}--\ref{sec:sharp} treat triangles and duality.
Section~\ref{sec:generic} gives a planar bound of four on the order
for a residual set of norms, simultaneously on all smooth convex
tables. For arbitrary norms and positively curved tables, the
fourth jets of six arcs determine their analytic germs at almost
every orbit of an open triangular family. Section~\ref{sec:rational} proves
Theorem~\ref{thm:rational} by studying the branching of tangent chords.

\section{A nine-flight family}\label{sec:nonagon}

We begin with the two independent variables of a planar orbit.
A \emph{block} will be a consecutive chain of flights whose momenta
depend on the same variable. The boundary points separating the
blocks will be called \emph{switches}. We prescribe their positions
first, then determine the intermediate impacts by straight-line
intersection. There is one closing condition at the end of each block.

\subsection{A regular nonagon and two blocks of momenta}

Let \(J\) be counterclockwise rotation through \(\pi/2\), and take
indices modulo \(9\). Set
\[
 \alpha=\frac{\pi}{9},\quad b=\sin\alpha,\quad c=\cos\alpha,\quad
 r=\frac bc,\quad R=\frac1{2b},\quad h=\frac{2b^2}{c},\quad
 k=2hc=4b^2.
\]
The positively oriented reference nonagon has vertices \(q_j\) and
unit edge vectors \(v_j\) given by
\[
 e_j=(\cos 2j\alpha,\sin 2j\alpha),\quad w_j=Je_j,\quad
 q_j=-Rw_j,\quad v_j=ce_j+bw_j.
\]
Indeed \(q_{j+1}-q_j=v_j\) and \(v_{j-1}=ce_j-bw_j\).
At \(q_j\) the table will be tangent to \(e_j\) with inward normal
\(w_j\). The edge leaving this point has index \(j\).
The directions \(v_j\) have angles \((2j+1)\alpha\), so no two are
antipodal (Figure~\ref{fig:chains}).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,line cap=round]
  \foreach \j in {0,...,8}{
    \coordinate (q\j) at ({40*\j-90}:1.73);
    \node at ({40*\j-90}:2.08) {$q_{\j}$};
  }
  \foreach \j/\l/\col in {0/1/ink,1/2/ink,2/3/ink,3/4/ink,4/5/ink,
                           5/6/ochre,6/7/ochre,7/8/ochre,8/0/ochre}{
    \draw[\col,line width=.94pt] (q\j)--(q\l);
    \draw[\col,line width=.94pt,-{Stealth[length=4.6pt]}]
           (q\j)--($(q\j)!.60!(q\l)$);
  }
  \foreach \j in {1,2,3,4,6,7,8}{
    \draw[black!80,line width=1.05pt]
      ($(q\j)+({40*\j}:.30)$)--($(q\j)+({40*\j+180}:.30)$);
    \fill (q\j) circle (1.25pt);
  }
  \foreach \j in {0,5}{
    \begin{scope}[shift={(q\j)},rotate={40*\j}]
    \draw[line width=1.25pt] (-.42,.045) .. controls (-.14,-.015)
       and (.14,-.015) .. (.42,.045);
    \fill (0,0) circle (1.65pt);
    \end{scope}
  }
  \node[ink] at (.76,.25) {$t$};
  \node[ochre] at (-.76,-.25) {$s$};
  \begin{scope}[xshift=6.05cm]
    \draw[black!28,thin] (0,0) circle (1.73);
    \foreach \j in {0,...,8}{
      \pgfmathsetmacro{\ang}{40*\j+20}
      \draw[black!48,line width=1.6pt] ({\ang+174}:1.73)
         arc[start angle={\ang+174},delta angle=12,radius=1.73];
      \ifnum\j<5\def\col{ink}\else\def\col{ochre}\fi
      \draw[\col,line width=1.6pt] ({\ang-6}:1.73)
         arc[start angle={\ang-6},delta angle=12,radius=1.73];
      \fill[\col] (\ang:1.73) circle (1.6pt);
      \node at (\ang:2.08) {$v_{\j}$};
    }
    \node at (0,0) {$S^1$};
  \end{scope}
\end{tikzpicture}
\caption{Both panels are schematic. The two chains meet at \(q_0\)
and \(q_5\) (left). The nine intervals of normal directions alternate
with their antipodal copies in gray (right), with widths exaggerated.}
\label{fig:chains}
\end{figure}

Take \(t\) near \(0\), \(s\) near \(1\), and write \(z=s-1\).
The center of the family is \((t,z)=(0,0)\). Put
\[
 \ell=k(1-r^2/2),\qquad k_*=\frac{k}{2}(3-r^2),\qquad
 a=\frac{k}{2}(5-r^2),\qquad
 (k_j)_{j=0}^8=(k,\ell,k,\ell,k,\,k,k_*,k_*,k).
\]
All these constants are positive since \(r^2<1/3\).
In either block \(\sum k_j=2a\).
For a block with first edge \(i\) and last edge \(d\), use the data
\[
\begin{array}{c c c c l}
 i&d&u&\epsilon&C_i(u)\\ \hline
 0&4&t&-1& at^4/3\\
 5&8&z&+1& -a(4z^3+z^4)/3.
\end{array}
\]
The tangential quadratic coefficients are determined recursively by
\[
 \tau_i=kr,\qquad
 \tau_j=\frac{k_{j-1}-k_j}{r}-\tau_{j-1}\quad(i<j\leq d).
\]
Our dual arcs are the polynomial curves
\begin{equation}\label{eq:arcs}
 p_j=v_j+2r\epsilon(-1)^{j-i}u\,Jv_j
       +\frac{u^2}{2}(-k_jv_j+\tau_jJv_j)+E_j,\qquad i\le j\le d,
\end{equation}
where the only nonzero corrections in each block are
\begin{equation}\label{eq:corrections}
 E_{i+1}=\frac{C_i(u)}{2b}w_{i+1},\qquad
 E_{i+2}=-\frac{C_i(u)}{2b}w_{i+3}.
\end{equation}
A prime on \(p_j\) denotes differentiation in its block parameter.
Since \(C_i\) vanishes to order at least three,
\begin{equation}\label{eq:jets}
 p_j(0)=v_j,\qquad p_j'(0)=2r\epsilon(-1)^{j-i}Jv_j,\qquad
 p_j''(0)\cdot v_j=-k_j<0.
\end{equation}
Thus each arc has nonzero curvature and admits the choice of outer
normal \(v_j\) at its center. Already at \(j=0\) one sees the freedom
used here. A Euclidean unit momentum would satisfy
\(-p_0''(0)\cdot v_0=|p_0'(0)|^2=4r^2\), whereas \(k=4b^2<4r^2\).

\begin{lemma}\label{lem:identities}
The seven straight contacts satisfy
\begin{equation}\label{eq:flat}
 (p_{j-1}-p_j)\cdot e_j=0\qquad(j\ne 0,5).
\end{equation}
With \(P_j(U)=[c+hU(1-U)]e_j+b(1-2U)w_j\), the four end momenta are
\begin{equation}\label{eq:parabolas}
 p_0=P_0(t),\quad p_4=P_5(1+t),\quad
 p_5=P_5(1-s),\quad p_8=P_0(s).
\end{equation}
The two sums on the reference polygon are
\begin{equation}\label{eq:sums}
 \begin{aligned}
 S_0(t)&=\sum_{j=0}^4 p_j\cdot v_j=5-at^2+at^4/3,\\
 S_5(z)&=\sum_{j=5}^8 p_j\cdot v_j=4-az^2-a(4z^3+z^4)/3.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
At a straight contact the constant tangential components are both \(c\).
The alternating signs compensate for \(Jv_{j-1}\cdot e_j=b\) and
\(Jv_j\cdot e_j=-b\). Equality of the quadratic coefficients is
\(b(\tau_{j-1}+\tau_j)=c(k_{j-1}-k_j)\).
The corrections affect only the jumps at \(i+1,i+2,i+3\).
At the two outer indices they are normal to the respective lines,
and at the middle index we use
\(w_{i+1}+w_{i+3}=2\cos(2\alpha)w_{i+2}\).
This proves \eqref{eq:flat} regardless of the choice of \(C_i\).

In the first block the successive \(\tau_j\) are
\(kr(1,-1/2,0,1/2,-1)\). In the second, \(\tau_7=-\tau_6\) and
\(\tau_8=-kr\). Hence the second derivatives at the two ends of
each block are
\[
 -k v_i+krJv_i=-2h e_i,\qquad
 -k v_d-krJv_d=-2h e_{d+1}.
\]
Using \(2rb=h\) and \(2rc=2b\) in the linear terms gives
\eqref{eq:parabolas}. Finally \(w_{i+1}\cdot v_{i+1}=b\) and
\(w_{i+3}\cdot v_{i+2}=-b\), so each correction contributes \(C_i/2\)
to the sum. The uncorrected quadratic contribution is \(-au^2\)
in either block, proving \eqref{eq:sums}.
\end{proof}

\subsection{Curved contacts and constant signed action}\label{sec:curves}

Put \(x=s+t\) and \(y=s-t\). Both are near \(1\).
For \(j=0,5\) let \(\sigma_0=-1\), \(\sigma_5=1\) and define
\[
 D_j(U)=\sigma_j h(U-1)e_j-2b w_j .
\]
Subtracting two values of \(P_j\) factors out the difference of their
arguments, leaving a vector depending only on their sum. In particular,
\eqref{eq:parabolas} gives
\begin{equation}\label{eq:jumps}
 p_8-p_0=yD_0(x),\qquad p_4-p_5=xD_5(y).
\end{equation}
Thus a single variable determines the normal direction at each curved
contact even though both momenta enter the jump.

\paragraph{Choosing the support values.}
For the seven straight contacts let \(X_j\) be arbitrary points on
\(q_j+\R e_j\). At the other two contacts we seek points \(X_0(x)\)
and \(X_5(y)\) with normals \(D_0(x)\) and \(D_5(y)\), respectively.
Use \(X_9=X_0\) and form the signed action
\begin{equation}\label{eq:action}
 \A=\sum_{j=0}^8 (p_{j-1}-p_j)\cdot X_j
   =\sum_{j=0}^8 p_j\cdot(X_{j+1}-X_j).
\end{equation}
The first expression is independent of the seven free choices by
\eqref{eq:flat}. The second becomes the perimeter once each edge is
an outward normal to its momentum arc.

Give the two curved arcs the same support value
\(D_j(U)\cdot X_j(U)=f(U)\), with \(f(1)=1\) and \(f'(1)=0\).
Since \(D_j(U)\cdot q_j=1\), evaluating first at the reference vertices
and then moving the two contacts gives
\begin{equation}\label{eq:split}
 \A=S_0(t)+S_5(z)+y\bigl(f(x)-1\bigr)+x\bigl(f(y)-1\bigr).
\end{equation}
Only the last two terms can couple the parameters. In fact
\[
 \partial_s\partial_t \A
 =(\partial_x^2-\partial_y^2)\bigl(yf(x)+xf(y)\bigr)
 =y f''(x)-x f''(y).
\]
Since \(x,y\) vary independently near \(1\), this vanishes precisely
when \(f''(U)/U\) is constant. With the constant \(a\) of
\eqref{eq:sums} the normalized solution is
\begin{equation}\label{eq:cubic}
 f(U)=1+\frac a6(U^3-3U+2).
\end{equation}
Indeed, the change in \eqref{eq:split} is now
\begin{align*}
 y\bigl(f(x)-1\bigr)+x\bigl(f(y)-1\bigr)
 &=\frac a3\bigl(s^4-t^4-3s^2+3t^2+2s\bigr)\\
 &=a(t^2+z^2)-\frac a3t^4+\frac a3(4z^3+z^4).
\end{align*}
The quadratic terms explain the choice of \(a\), and the remaining
terms are exactly \(-C_0(t)-C_5(z)\). By \eqref{eq:sums},
\begin{equation}\label{eq:nine}
 \A(t,s)\equiv 9.
\end{equation}

\paragraph{Realizing the two supports.}
The equations \(D_j\cdot X_j=f\) and \(D_j'\cdot X_j=f'\)
have the unique solution
\begin{equation}\label{eq:curves}
 X_j(U)=\frac{\sigma_j f'(U)}{h}\,e_j
       +\frac{(U-1)f'(U)-f(U)}{2b}\,w_j .
\end{equation}
Differentiation gives \(D_j\cdot X_j'=0\) and
\(D_j\cdot X_j''=-D_j'\cdot X_j'=-aU\).
At \(U=1\) the point is \(q_j\) and the tangent vector is
\(\sigma_j(a/h)e_j\). Hence each arc is a smooth graph
\(q_j+\xi e_j+g_j(\xi)w_j\). Since \(\xi'(1)=\sigma_j a/h\)
and \(w_j\cdot X_j''(1)=a/(2b)\),
\begin{equation}\label{eq:tablecurvature}
 g_j(0)=g_j'(0)=0,\qquad
 g_j''(0)=\frac{h^2}{2ba}
 =\frac{b}{c^2(5-r^2)}<2b=\frac1R .
\end{equation}
Here \(c^2>3/4\) and \(r^2<1/3\). Both graphs are strictly convex
near zero and the \(D_j\) point outwards. For the other seven graphs
set \(g_j=0\). We next show that a common table can retain the arcs
needed for a quantitative estimate.

\subsection{The two closing chords}\label{sec:closure}

The action identity holds before the seven free contacts are located.
This permits us to differentiate it while choosing those contacts
along the chains.

\begin{lemma}\label{lem:close}
For all \((t,s)\) near \((0,1)\) there are smooth choices of the seven
straight contacts, equal to \(q_j\) at the center, such that each
\(X_{j+1}-X_j\) points along the outward normal at \(p_j\).
All nine contacts are transverse.
\end{lemma}

\begin{proof}
Write \(\Delta_j=X_{j+1}-X_j\). For any smooth choices on the
seven lines, differentiation of \eqref{eq:action} gives
\[
 \dd\A=\sum_{j=0}^8 \dd p_j\cdot\Delta_j
       +\sum_{j=0}^8(p_{j-1}-p_j)\cdot\dd X_j .
\]
Every term of the second sum vanishes by \eqref{eq:flat},
\eqref{eq:jumps} and \(D_j\cdot X_j'=0\) at the curved contacts.
Taking the two coefficients of \(\dd t,\dd s\) in \eqref{eq:nine}
therefore gives
\begin{equation}\label{eq:stationary}
 \sum_{j=0}^4 p_j'\cdot\Delta_j=0,\qquad
 \sum_{j=5}^8 p_j'\cdot\Delta_j=0.
\end{equation}

Start at \(X_0(x)\). For \(j=0,1,2,3\) follow the line through
\(X_j\) perpendicular to \(p_j'\) to its intersection with the next
contact line. Explicitly,
\begin{equation}\label{eq:forward}
 X_{j+1}=q_{j+1}+
 \frac{p_j'\cdot(X_j-q_{j+1})}{p_j'\cdot e_{j+1}}\,e_{j+1}.
\end{equation}
At the center the denominator has absolute value \(2rb>0\)
by \eqref{eq:jets}, and \(p_j'(0)\cdot v_j=0\). Thus the
construction reaches \(q_{j+1}\) at each step and is smooth nearby.
The first four terms in the first sum of
\eqref{eq:stationary} now vanish. Consequently
\(p_4'\cdot(X_5(y)-X_4)=0\), with \(X_5(y)\) already prescribed.

Starting at \(X_5(y)\), use \eqref{eq:forward} for \(j=5,6,7\).
The same denominator test applies. Now the second sum in
\eqref{eq:stationary} gives \(p_8'\cdot(X_0(x)-X_8)=0\).
All nine displacements are therefore normal to their dual arcs.

At the center \(\Delta_j=v_j\), the chosen unit outer normal.
By continuity the displacements stay nonzero and point outwards
on a common neighborhood. At contact \(j\) their incoming and
outgoing components along the inward table normal are initially
\(v_{j-1}\cdot w_j=-b\) and \(v_j\cdot w_j=b\).
These strict signs persist as the points and normals vary.
\end{proof}

\section{A lower bound for the collision area}\label{sec:area}

We now prove Theorem~\ref{thm:examples}(i). Local closure is
insufficient for an area bound. We must keep the whole parameter
square on a single pair of ovals, including the portions of the
seven lines reached by the forward intersections. Set
\[
 \mathcal R=\{(t,z):|t|,|z|\le e_*\},\qquad e_*=1/50.
\]
We use rational interval bounds below. The arithmetic for each
bound is given in the routine \texttt{nonagon()}.

\subsection{Separation of the dual arcs}\label{sec:arcs}

Write \(p_j=A_jv_j+B_jJv_j\) using \eqref{eq:arcs}.
For interval evaluation use the polynomials
\((1+r^2)(A_j-1)\) and \((1+r^2)B_j/r\) in \(r^2,t,z\).
Indeed the recurrence for \(r\tau_j/k\) starts at \(r^2\) and
subtracts the previous term from \((k_{j-1}-k_j)/k\).
The two corrections contribute \(C_i/2\) each to \(A_j\) and
\(\pm C_i/(2r)\), respectively, to \(B_j\). The root \(b\)
lies between \(34202014332566/10^{14}\) and \(34202014332568/10^{14}\),
by evaluating \((6b-8b^3)^2-3\) at the endpoints and using monotonicity
on \((0,1/2)\). We enclose \(c=\sqrt{1-b^2}\) by integer square roots
and round interval endpoints outwards on \(10^{-14}\mathbb Z\).
With \(\lambda_j=-A_j'/B_j'\), direct substitution on \(\mathcal R\)
gives
\[
\begin{aligned}
 &B_j'\ne0,\qquad |\lambda_j|<3/100,\qquad
 A_j''+\lambda_j B_j''<-1/4,\\
 &|A_j-1|+|B_j|<17/1000,\qquad A_j+\lambda_j B_j>998/1000 .
\end{aligned}
\]

Thus the dual arcs have nonzero speed and positive curvature with outward normals
along \(v_j+\lambda_j Jv_j\). They support their own arcs strictly, since the
second derivative bound gives strict concavity as a graph in the monotone \(B_j\)
coordinate. The angular distance to any other signed center is at least \(\pi/9\). Their entire arcs
project onto this same unnormalized normal by at most
\[
 c+17/1000+(3/100)(1017/1000)<998/1000.
\]
A centered ball of radius \(1/2\) also lies strictly below all these supports.

To realize the arcs without losing the endpoints, lengthen them slightly,
preserving all strict bounds by compactness. Take the support of their convex hull
with the half-radius ball and their antipodes. It is even, positive and at most
\(1.017\) after sufficiently small extension. It coincides on neighborhoods of the
required closed normal intervals with the smooth supports of the arcs. Convolve in
angle with a smooth nonnegative even approximate identity. This averages rotated
supports, so the result is a smooth support with nonnegative radius. Add a small
positive constant to make the radius strictly positive. Restore the original smooth
supports with fixed smooth cutoffs on the interior of the lengthened normal
intervals, equal to one on the required intervals. Convergence is smooth there, so
the transition retains positive radius. Use antipodal cutoffs. We obtain
\(F|_{S^1}<51/50\), and the support calculation in Section~\ref{sec:dualbody} gives
strong convexity.

\subsection{Uniform first hits}

Write \(X_j=q_j+\xi_j e_j+g_j w_j\). The switch formulas at \(U=1+u_0\) are
\[
 \xi_j=\sigma_j a u_0(2+u_0)/(2h),\qquad
 g_j=a u_0^2(3+2u_0)/(12b),\qquad dg_j/d\xi_j=\sigma_j h u_0/(2b).
\]
Here \(u_0=z+t\) at \(j=0\) and \(u_0=z-t\) at \(j=5\). Thus \(|g_j|<1/500\), \(|dg_j/d\xi_j|<1/60\) on
the required arcs. On each edge leading to a flat, solve the normal condition by
\[
 \xi_{j+1}=\frac{(-b-\lambda_j c)\xi_j+(c-\lambda_j b)g_j+\lambda_j}
                    {b-\lambda_j c}.
\]
This follows by pairing the chord with \(Jv_j-\lambda_j v_j\). The denominator
exceeds \(3/10\). The two last chords in the blocks also satisfy the normal
condition because differentiating the constant action in that block parameter
leaves only the last summand \(p'_j\cdot(X_{j+1}-X_j)\). This argument holds
throughout the square.

Divide each of the two intervals into 16 equal parts.
On each resulting rectangle, evaluate \(\lambda_j\) on the subinterval
of its own variable. Start the recurrence at \(j=0,5\) with the
displayed switch bounds, putting \(g_j=0\) at every subsequent flat.
The \(16\times16\) rational subdivision in \texttt{nonagon()} verifies
\(|\xi_j|<23/100\) at all contacts. Each contact is within \(0.24\) of its
reference vertex and inside
the disk of radius \(8/5\), since
\((R+1/500)^2+(23/100)^2<(8/5)^2\). Therefore each chord has projection \(>0.52\)
on \(v_j\). The incoming and outgoing projections of the unnormalized normals
\(v_j+\lambda_jJv_j\) onto the inward graph conormals have opposite signs and
absolute value greater than \(1/4\) as checked in the program, and the momentum
jumps are outward. The nine contact sets are disjoint, proving minimality of the
period.

To complete the table, use the following strict margin. Between two different
vertices the inward height difference in the first tangent frame is at least
\(2Rb^2\). Subtract at most \(0.24+1/500+(2R+0.48)/60\) for
the displacement of the other point, the height of the graph and the slope
correction, respectively. The remainder is positive. For the
curved contacts extend the graph convexly as in Section~\ref{sec:table}, using a
slightly longer interval with slopes still below \(1/60\). The bound also follows
by integrating the slope bound from a retained graph point. The disk of radius
\(8/5\) may be the enclosing constraint. The origin is strictly inside all
constraints before smoothing.
A smooth maximum as in Section~\ref{sec:table} retains these compact contact sets
and transversality gives first hits. Hence the whole square is realized on a common
smooth convex table in that disk. By \eqref{eq:nine} and positive orientation each
orbit has Minkowski perimeter nine.

\subsection{Normalization and disjointness}

At switch 0 let \(Q(\xi)\) be the curve in the indicated graph coordinate and
\(\mu=p_0(t)\cdot Q'(\xi)\). In \((x,t)\) coordinates
\[
 \xi_x=-ax/h,\qquad \partial_t\mu\big|_x=h(1-2t)+h(x-1)=hy .
\]
This parametrization is one-to-one on the square, by monotonicity first in \(x\)
and then in \(t\) at fixed \(x\). The signed determinant in \((x,t)\) is \(-axy\).
Since the change from \((t,z)\) to \((x,t)\) has determinant \(-1\),
the determinant in \((t,z)\) is \(axy=a((1+z)^2-t^2)>0\).
The image of the open square is therefore open. Its canonical area is
\[
 \int_{-e_*}^{e_*}\int_{-e_*}^{e_*} a((1+z)^2-t^2)\,dt\,dz
   =4ae_*^2>9/5000.
\]
For a Euclidean arclength element \(ds\) with unit tangent \(T\), the outgoing
tangential momentum ranges over \((-F(T),F(T))\) by convexity and reversibility.
Total section area is \(2\int F(T)\,ds\), bounded above by \(2(51/50)2\pi(8/5)\).
Indeed perimeter is monotone for planar convex bodies, as follows by integrating
projection widths over angles in \([0,\pi]\). Each projected total variation equals
twice the width and the integral of the absolute projected unit tangent over that
angle range is two. The nine images of the open square have equal area by
symplectic
invariance. Their positions lie in disjoint neighborhoods. With
\(\pi<22/7\) and the above enclosure for \(b\) we get, for
\(C=2(51/50)\cdot2(22/7)(8/5)\),
\[
 \frac{4ae_*^2}{C}>\frac1{12000},\qquad
 \frac{9\cdot4ae_*^2}{C}>\frac1{1300}.
\]
Time reversal fixes the position and negates the tangential
momentum, so it preserves area. The reversed images are disjoint
from the original ones: from the neighborhood of \(q_j\) the next
hit would have to lie near both \(q_{j-1}\) and \(q_{j+1}\). Thus
the total fraction for least period nine exceeds \(1/650\).
This proves the first assertion of Theorem~\ref{thm:examples}.

\subsection{Convex tables with two derivatives of control}\label{sec:convexlimit}

\begin{proof}[Proof of Theorem~\ref{thm:examples}(ii)]
The radius of curvature of a dual arc at its center is
\(|p_j'(0)|^2/k_j=4r^2/k_j\) by \eqref{eq:jets}. This suggests letting the turning angle
decrease. We must still make the two chains end on the same parabolas
and give them equal quadratic contributions to the action.

Let \(q=4n+1\) or \(4n+3\), \(n\ge2\), and repeat the regular polygon construction
with \(\alpha=\pi/q\) and switches at \(0\) and \(2n+1\).
Use the same formulas for \(b,c,r,R,h,k\), and put
\(2a=(2n+1-r^2)k\). Number the edges of each block locally from \(0\)
to \(K\). Use \(k_0=k_K=k\) in this local numbering and give the
internal edges the coefficients
\[
\begin{array}{c|c|c|c}
 &K& k_j/k\ (j\text{ odd})& k_j/k\ (j\text{ even})\\ \hline
 \text{first}&2n& 1-r^2/n & 1\\[2pt]
 \text{second }(q=4n+1)&2n-1& 1+(1-r^2)/(2n-2)&1+(1-r^2)/(2n-2)\\[2pt]
 \text{second }(q=4n+3)&2n+1& 1-(1+r^2)/(2n)&1-(1+r^2)/(2n).
\end{array}
\]
These positive coefficients sum to \(2a\) in each block, including
the endpoints. Write \(S=\sum_{j=1}^{K-1}(-1)^{j-1}k_j\).
The recurrence for \(\tau_j\) with \(\tau_0=kr\) gives
\[
 \tau_K=(-1)^Kkr+\frac{(-1)^{K-1}k+2(-1)^K S-k}{r}.
\]
In the first block \(S=k(1-r^2)\), and in the second \(S=0\).
Thus both terminal coefficients are \(-kr\). The initial linear signs
in \eqref{eq:arcs} are again \(-,+\), respectively, and both terminal
signs are negative. The end momenta are therefore
\(P_0(t),P_{2n+1}(1+t)\) on the first block and
\(P_{2n+1}(1-s),P_0(s)\) on the second.

Use \eqref{eq:corrections} at local indices \(1,2\), both internal,
with \(C=at^4/3\) and \(C=-a(4z^3+z^4)/3\), respectively.
The corrections preserve the three affected flat laws and the reference sum is
\[
 q-a(t^2+z^2)+\tfrac a3(t^4-4z^3-z^4).
\]
The displacement terms from \eqref{eq:cubic} cancel its variable
part. The intersections in \eqref{eq:forward} still have central
denominator of magnitude \(2rb\), and the two action derivatives
close the final chords. At the curved contacts the graph comparison is
\[
 g''(0)=\frac{h^2}{2ba}
       =\frac{b}{c^2(2n+1-r^2)}<2b.
\]
Consequently the convex completion and the first-hit argument of
Section~\ref{sec:table} apply locally, using the strict supporting lines of the
regular polygon. The absolute initial Jacobian is again \(a\),
and the \(q\) contact neighborhoods are disjoint.

It remains to choose the dual oval with quantitative control.
Let \(H_j\) be the support of the \(j\)-th patch as a function
of its normal angle. At all
centers its local radii \(4r^2/k_j=\sec^2\alpha/(k_j/k)\) tend
uniformly to \(1\). Hence the local supports have value \(1\), first
derivative zero and second derivative \(o(1)\) at their centers.
On disjoint intervals of radii \(\eta_j\), including antipodes, arrange
\(\lvert H_j''\rvert\le\delta_n\), where
\(\delta_n=\max_j|4r^2/k_j-1|+1/n\).
Then \(|H_j'|\le\delta_n\eta_j\) and
\(|H_j-1|\le\delta_n\eta_j^2/2\). Multiply \(H_j-1\) by a fixed
smooth cutoff rescaled to the interval and equal to one on its
middle half. The factors \(\eta_j\) and \(\eta_j^2\) cancel the scaling
of the first two cutoff derivatives. Disjointness gives \(\|H-1\|_{C^2}=O(\delta_n)\)
independently of the number of intervals. Thus \(H+H''>0\) for
large \(n\). For the finitely many smaller \(n\) use the logarithmic
cutoff of Section~\ref{sec:dualbody}. The resulting smooth norms restrict
to \(H\) on \(S^1\), as required.
\end{proof}

\section{From momentum patches to billiard orbits}\label{sec:assembly}

Write \(m=d-1\). The two scalar sums in \eqref{eq:stationary}
generalize to \(2m\) linear dependencies among the equations for
the positions. A flat contact leaves \(m\) position coordinates free.
At a switch we prescribe one of them and keep \(m-1\) free. We will
first use \(2m\) switches so that the number of free coordinates
equals the number of independent equations. Two extra switches will
require two extra relations.

\subsection{The position equations}\label{sec:positions}

Take a cyclic reference \(q\)-gon \(Q_{j+1}-Q_j=L_jv_j\), where the \(v_j\) are
unit vectors and \(L_j>0\). Use \(2m\) real parameters \((t_i,z_i)_{i=1}^m\),
paired by coordinate. A block of flights uses an \(m\)-tuple \(u\), one parameter
from each pair. At the \(2m\) switches one coordinate changes from one member of
its pair to the other. Each parameter occurs and each coordinate changes twice. On
each edge take a smooth rank \(m\) momentum map \(p_j(u)\) into a dual surface
patch with outward normal \(v_j\) at zero. Here \(v_j\) denotes the direction of
the actual reference flight. Its momentum need not be \(v_j\).

At a flat contact let \(X_j=Q_j+\zeta_j\) with \(\zeta_j\) in its tangent space. At a
switch of coordinate \(i\) prescribe a plane curve point depending on the parameters
through a scalar, centered at \(Q_j\), and add a free vector \(\zeta_j\)
perpendicular to that plane. Require the jump to be normal for every parameter
value, with the correct strict crossing signs at zero. At zero the incoming and
outgoing derivatives must agree in all coordinates except \(i\) at a switch, with
both \(i\)-columns lying in the plane. The signed action
\[
 \A=\sum_j(p_{j-1}-p_j)\cdot X_j
          =\sum_jp_j\cdot(X_{j+1}-X_j)
\]
is independent of the free vectors.
\begin{lemma}\label{lem:positions}
Suppose the action is constant in the parameters. Then near zero the free
coordinates are uniquely determined smooth functions of the parameters making every
displacement an outward normal to its momentum patch. If the patches and walls are
realized on a single dual body and convex table with first hits, the resulting
family contains an open set of fixed points of \(B^q\). A contact
neighborhood visited only once gives least period \(q\).
\end{lemma}

\begin{proof}
Put \(M_j=D_up_j\), \(Y_j=M_j^{\mathsf T}(X_{j+1}-X_j)\). Differentiate the action
with the free vectors fixed. Terms involving derivatives of \(X_j\) vanish by
tangency. The sums of the scalar rows of \(Y\) labeled by any one parameter vanish.
These \(2m\) dependencies have nonempty disjoint supports. Thus the affine map
\(\zeta\mapsto Y\) takes values in the subspace of arrays with these sums zero. Its
dimension is \(qm-2m\), equal to the number of free coordinates. At zero the
reference positions solve the system. The kernel of the linear part satisfies
\[
 M_j^{\mathsf T}\zeta_{j+1}=M_j^{\mathsf T}\zeta_j.
\]
Across a flat the projected values agree by differentiation of the jump condition.
At a switch they agree by the column requirements, with entry \(i\) zero. Hence a
single vector of projected coordinates has all entries zero, since each coordinate is changed at
some switch. Each \(\zeta_j\) lies on the line \(\R v_j\), so transversality gives
\(\zeta_j=0\). The system stays invertible nearby. Solving it smoothly gives all
normal equations, with positive multipliers by continuity. This argument treats
visits to one flat as separate unknown positions on the same plane.

If a parameter variation fixes one outgoing state to first order,
smooth flight and reflection propagate this property to all subsequent states.
Since every parameter enters some momentum immersion, the variation is zero. The
inverse function theorem gives openness. A
single switch whose neighborhood is visited only once excludes any shorter return.
\end{proof}

\paragraph{Switching a coordinate more than twice.}
Here is the extension of Lemma~\ref{lem:positions} that lets us
prescribe the parity. Allow \(2\nu\) switches, with every coordinate
still changed at least twice. At every switch require, throughout
the parameter neighborhood, that the two derivatives in the changing
coordinate lie in its plane, and that the derivatives in each
unchanged coordinate have equal projections on the free space.

For one coordinate sum its rows of \(Y\) over a maximal uninterrupted
interval of use of one label, from a switch \(a\) to the next switch
\(b\) of that coordinate. This sum is independent of \(\zeta\):
internal terms cancel by flat matching or equality of the free
projections, and the end terms vanish by the plane condition.
We require each such sum to vanish separately, not just the sum for
all occurrences of a label. These are \(2\nu\) relations with disjoint
supports for \(qm-2\nu\) free coordinates. The kernel and openness
arguments of the lemma are unchanged.

For clarity, put \(R_j=X_j-Q_j\) at \(\zeta=0\), so \(R_j=0\) except
at switches. For a label derivative \(\partial\) on \([a,b)\) its
row sum is exactly
\begin{equation}\label{eq:interval}
 \partial\sum_{j=a}^{b-1}p_j\cdot(Q_{j+1}-Q_j)
 +\sum_{a<j<b}\partial(p_{j-1}-p_j)\cdot R_j
 +(\partial p_{b-1})\cdot R_b-(\partial p_a)\cdot R_a .
\end{equation}
The opposite end momenta \(p_{a-1},p_b\) do not use this label.
Thus the last two terms, too, are derivatives of the corresponding
jump supports on \(R_j\), since the jumps annihilate \(\partial R_j\).
We read intervals cyclically. This formula will let us allocate
the action one interval at a time.

\subsection{Convex completion of the table}\label{sec:table}

At each flat require that all reference contacts outside that face are strictly on
its interior side. All prescribed visits to the same plane use that one face. At a
switch require the same strict inequality at all other contacts and a locally
convex graph towards the interior. All prescribed switch curves below have strictly
positive plane curvature and are translated along the plane complement.

In coordinates with inward height \(\rho\) and one tangent coordinate \(x\) the
switch condition is \(\rho\ge g(x)\), with \(g(0)=g'(0)=0\). Extend the second
derivative by multiplying by a nonnegative cutoff supported in the local interval
and equal to one on a smaller interval, then integrate twice. This is convex and
has arbitrarily small global slope when the interval shrinks. The strict margins at
other sites persist. A flat has \(g=0\). Include a large enclosing ball and form
the constraints \(g(x)-\rho\le0\) and \(|X|^2-R_0^2\le0\). They have a common
strict interior point, for instance the mean of the vertices after sufficiently
small extensions. Use a smooth maximum, iterating
\[
 M_\epsilon(a,b)=\tfrac12(a+b+\rho_\epsilon(a-b)),
\]
where \(\rho_\epsilon\) is \(|\cdot|\) convolved with an even smooth probability
density supported in \((-\epsilon,\epsilon)\). This function is convex, increasing
in each input in the weak sense, equals the maximum when separated by \(\epsilon\),
and exceeds it by at most \(\epsilon/2\). For finitely many constraints take the
error sufficiently small. All retained contact neighborhoods agree exactly with the
prescribed surfaces, even when a flat has many visits. The zero level is regular
since the convex function has a strictly negative value somewhere. The strict
sublevel is the desired smooth convex table.

Every open chord between its prescribed endpoints lies in the interior. Otherwise a
support plane at an interior point of the chord contains both endpoints, contrary
to transversality. This also proves first hits after shrinking the parameter set.

\subsection{Completion of the dual body}\label{sec:dualbody}

For a smooth positively curved local patch use its outward unit normal \(n\) as
coordinate. Its support \(H\) satisfies \(p=Hn+\nabla_S H\) and
\(\nabla_S^2H+HI>0\). If its center is the unit vector \(v=n\), then \(H(v)=1\),
\(\nabla_S H(v)=0\). For finitely many such centers distinct modulo sign, use
disjoint small spherical caps including the antipodes. Set \(G=H-1\) and multiply
it on a cap of radius \(\eta\) by
\[
 \chi(1+M^{-1}\log(r/\eta)),
\]
where \(r\) is spherical distance to the center, \(\chi\) is smooth, one below zero
and zero above one, with values in \([0,1]\). Set the cutoff equal to one at the
center. Its first two derivatives are \(O(1/(Mr))\), \(O(1/(Mr^2))\). Since
\(G=O(r^2)\), \(\nabla G=O(r)\), the new support matrix is a convex combination of
the old one and \(I\), plus \(O(1/M)\). It stays positive for large \(M\). Copy at
antipodes.

For Theorem~\ref{thm:smooth} the altered centers are fixed, the intrinsic charts tend
smoothly to spherical charts, and normals at some centers can tilt slightly. Invert
the normal maps on smaller fixed caps by smooth local inversion. Their supports
tend smoothly to one there. Ordinary fixed cutoffs of \(H-1\) now suffice, again
copied at antipodes. Repeated visits must prescribe the very same patch.

In both cases \(F(x)=|x|H(x/|x|)\) is positive, even and convex. Its Hessian on
\(x^\perp\) is the support matrix divided by \(|x|\) and its kernel is radial.
Convexity across zero follows on lines by evenness. Thus \(\dd F\otimes\dd F+F D^2F>0\),
since \(\dd F(x)x=F(x)>0\). This gives the required norm and realizes the momentum
patches exactly.

\section{Changing a transverse frame on one side}\label{sec:bend}

At a switch one momentum coordinate must lie in the plane of the
reference polygon. To use a different coordinate at the next switch,
we replace one side by a slightly bent chain. In dimension three the
simplest change exchanges the in-plane transverse direction and the
vertical axis up to a sign. Two reflections suffice for the exchange.
Several such pairs also cancel the vertical displacement.

Fix an oriented plane, write \(J\) for its quarter-turn, and take fixed orthogonal
unit axes \(E_2,\ldots,E_m\) perpendicular to it. In a planar direction \(v\) use
the transverse basis
\[
 \mathcal E(v)=(Jv,E_2,\ldots,E_m).
\]
For two distinct unit directions \(a,b\) denote by \(R(a,b)\) reflection with
normal \(b-a\). It takes \(a\) to \(b\). At an ordinary planar turn its matrix in
the two transverse bases is \(D=\operatorname{diag}(-1,1,\ldots,1)\). In spherical
momentum coordinates \(S_{v,W}(u)=v\sqrt{1-|u|^2}+Wu,\ |u|<1\), simultaneous
reflection of \(v,W\) realizes exactly the full flat law. Here \(W\) denotes an
orthonormal list of transverse columns.

Let \(U_l\), \(l\ge2\), send the first basis vector to the \(l\)-th, the \(l\)-th
to minus the first, and fix the others. Set \(U_1=I\). We will join frames of the
form \(\mathcal E(v)D^pU_i\), \(p=0,1\). The frame with coordinate \(i\) in the
plane has the other coordinates on fixed transverse axes. At a switch the incoming
and outgoing planar columns may have different signs in the respective moving
bases.

\subsection{Two turns realizing a quarter-turn}\label{sec:double}

Write \(c_0=\cos\theta,\ s_0=\sin\theta\) for a small positive angle. In the
coordinates of a planar bisector, its left normal and \(E_l\), set
\[
 A=(c_0,-s_0,0),\quad B=(c_0,s_0,0),\quad
 z=\frac{s_0(c_0-\sqrt2)}{1+s_0^2},\quad x=c_0-s_0z,\quad C=(x,0,z).
\]
Then \(x^2+z^2=1\). The two normals \(C-A,B-C\), divided by \(s_0\), are
\[
 (-z,1,z/s_0),\qquad (z,1,-z/s_0).
\]
Their common perpendicular is \((1,0,s_0)\). The product \(R(C,B)R(A,C)\) takes
\(A\) to \(B\) and fixes this perpendicular. The orientation-preserving isometry
taking \(A,JA,E_l\) to \(B,E_l,-JB\) does the same, since \((1,0,s_0)=c_0 A+s_0
JA+s_0 E_l=c_0 B-s_0 JB+s_0 E_l\). The two independent vectors determine the direct
isometry in this three-space. All other axes are fixed. Thus the transverse action
is \(U_l\). Negating \(z\) in the third component of \(C\) only gives \(U_l^{-1}\).

A pair of double turns of opposite signs realizes \(I\). Three of alternating signs
realize the first sign's quarter-turn. Give their intermediate \(C\)-flights
weights \(1,1\) or \(1,2,1\), respectively. The transverse displacement cancels
exactly in each group. The intervening \(A,B\) flights are planar.

\subsection{A chain with prescribed end frames}\label{sec:chain}

Before the replacements all sites lie in the same plane.
Suppose a side of length \(L\) and direction \(v\) has strict support
against all other sites on its inward side, apart from its endpoints. Require
strict support also for the two adjacent contact planes at all sites other than
their own. Use a chain of turns with transverse product
\[
 D^q U_j U_i^{-1} D^p
\]
where \(p,q\in\{0,1\}\) absorb the ordinary planar turns before and after the
chain. For \(i\ne j\) insert the inverse group for \(i\) first and the forward
group for \(j\) next, omitting index 1. Use an identity group for every remaining
\(l\ge2\). When \(i=j\) use all identity groups. Prefix or suffix one ordinary
planar turn of angle \(2\theta\) as indicated by the two \(D\)'s. Each double turn
has planar endpoints separated by \(2\theta\). Center the list of planar directions
about \(v\). There are at most \(4(m-1)+4+2\) small turns. When \(m=1\), a required
parity change alone needs just one ordinary turn, and the identity needs no
replacement.

Give each distinct occurrence of a planar edge initial weight one and use the
indicated weights on the intermediate directions, counting a shared edge only once.
All transverse components cancel. Cancel the \(Jv\)-component by increasing the
weight at the extreme planar direction with opposite sign, if needed. Its weight
stays bounded as \(\theta\downarrow0\) since the error is \(O(\theta)\) and the
extreme sine is of order \(\theta\). All weights have limits by the formulas.
Rescale by a common positive factor to obtain displacement \(Lv\). Each weight has
a positive limit.

All the small inward normals, normalized or divided by their angular scales,
approach positive multiples of
\[
 Jv,\qquad Jv\pm(\sqrt2-1)E_l.
\]
Their mutual scalar products are strictly positive, and their planar components
point inward. For a small turn from \(v_{a-1}\) to \(v_a\) with inward normal
\(n_a=v_a-v_{a-1}\), its projections on those two directions are respectively
negative and positive. Projections on all earlier chain directions are negative and
on all later ones positive, by the pairwise products. Consequently its plane
strictly supports every other vertex of the chain. For sites off the original side
the limiting strict margin applies. The two endpoint turns remain planar, and
support the interior chain vertices by transversality and the limiting positive
subdivision. All other strict inequalities persist. This argument allows
simultaneous replacements on separated sides. Their limiting vertices are convex
combinations of old endpoints, and the limiting normals have positive inward planar
component.

All new directions in a chain are distinct, since projection onto \(Jv\) increases
strictly across its successive turns. The new directions are close to \(v\), so
distinctness modulo sign across disjoint original direction caps persists.

\subsection{An exchange in three turns}\label{sec:exchange}

For short periods we want to move just one transverse axis into
the plane. Write \(S\) for the interchange of \(Jv\) and a chosen
axis \(E\) in the moving bases. We can realize \(S\) with three
small turns, with no net displacement along \(E\).

In coordinates along the central direction, its left normal and
\(E\), take the four unit directions
\[
 (c,-s,0),\quad (a,-s/2,ts/2),\quad
 (a,s/2,-ts/2),\quad (c,s,0),
 \qquad c=\cos\theta,\quad s=\sin\theta,
\]
where \(a>0\) is fixed by unit length. With equal weights the
last two components of the sum vanish. Divide the three normals
(successive differences) by \(s/2,s,s/2\), respectively. At
\(\theta=0\) their limits in the transverse plane have slopes
\(t,-t,t\) and first component one. The reflections and their
transverse matrices extend smoothly to this limit. With
\(u=\arctan t\), reflection with normal at angle \(u\) has matrix
\[
 P_u=\begin{pmatrix}-\cos 2u&-\sin 2u\\-\sin 2u&\cos 2u\end{pmatrix}.
\]
Thus the limiting product is \(P_u P_{-u}P_u=P_{3u}\), equal to
\(S\) at \(u=-\pi/12\). Its first diagonal entry has nonzero
\(u\)-derivative there. For small positive \(\theta\) choose
\(u(\theta)\) by the implicit function theorem to keep this entry
zero. Orthogonality and the signs of the off-diagonal entries give
exactly \(S\). These limiting normals have pairwise positive scalar
products and span the two transverse directions. We may prefix
ordinary small planar turns, recenter the list and adjust the
extreme weights as in Section~\ref{sec:chain}. The support proof
there applies unchanged, since \(|\tan(-\pi/12)|<1\).

\section{Prescribing the period}\label{sec:bounded}

We prove Theorem~\ref{thm:examples}(iii). To keep the number of
flights linear in \(m=d-1\), move the active column from \(1\) to
\(m\) and then back along the same list. In each block the frame
and coefficient problems now involve at most three space dimensions.
The intervals between changes of a given coordinate can now have
different lengths. We divide the prescribed action separately over
the blocks of each such interval.

Choose \(\nu=m\) or \(m+1\). Start with a regular \((6\nu+1)\)-gon
of side one. Use the switch list
\[
 A_1,\ldots,A_m,B_m,\ldots,B_1 .
\]
For \(\nu=m+1\) append another \(A_1,B_1\) at distinct sites, using
the same parameters. At \(A_i\) replace \(z_i\) by \(t_i\), and at
\(B_i\) change it back. Each block has three sides except the first
\(A_m B_m\), which has four. Set
\[
 \beta=\pi/(6\nu+1),\qquad b=\sin\beta,\quad c=\cos\beta,
 \quad r=b/c,\quad h=2b^2/c,\quad k=4b^2.
\]
At each switch the incoming and outgoing directions are \(ce-bw\)
and \(ce+bw\), where \(e\) is the tangent and \(w=Je\). The incoming
active column is \(-Jv\), the outgoing one \(-Jv\) at \(A_i\) and
\(+Jv\) at \(B_i\). All other columns agree across the switch.

Start with columns \((-Jv,E_2,\ldots,E_m)\) at \(A_1\). Replace the
second side of each block as follows. In \(A_i A_{i+1}\) exchange
\(Jv,E_{i+1}\) by Section~\ref{sec:exchange}. With the two ordinary
turns flanking this side the product on this pair is \(DSD=-S\).
Thus column \(i\) moves from \(-Jv\) to \(E_{i+1}\), and column \(i+1\)
from \(E_{i+1}\) to \(-Jv\). In \(B_{i+1} B_i\) prefix one small planar
turn to the exchange. The product is \(DSDD=DS\), taking column
\(i+1\) from \(+Jv\) to \(E_{i+1}\) and column \(i\) from \(E_{i+1}\) to
\(-Jv\). This restores the other columns in reverse order. In
each block with the same active coordinate at both ends, insert
small planar turns on the second side: one or two to give four
internal turns in an \(A_i B_i\) block, and one to give three in a
\(B_1 A_1\) block. These give the required signs. This includes
\(m=1\), when there are no exchanges.

The number of flights is
\[
 (6+7)(m-1)+(5+4)(1+\nu-m)=13m-4+9(\nu-m).
\]
Any even number of additional planar turns may be included on the
replaced side of the first \(B_1 A_1\), centering the turns about that side.
For each fixed list take \(\theta\) sufficiently small. Strict support,
positive limiting lengths and distinctness modulo sign follow from
Section~\ref{sec:chain} and oddness of the original polygon.

\subsection{Matching the dual patches at flat contacts}\label{sec:coefficients}

In a given block let \(M_l\) be the number of blocks in the current
uninterrupted interval of use of \(u_l=t_l\) or \(z_l\). Put
\(A_*=5\nu k\), \(a_l=A_*/M_l\) within this block, and
\[
 H(u)=\tfrac13\sum_{u_l=t_l}a_l t_l^4
       -\tfrac13\sum_{u_l=z_l}a_l(4z_l^3+z_l^4).
\]
Use the transported frames \(W_j\) and seek patches
\[
 p_j=v_j+2rW_ju+\tfrac12\sum_l D_{jl}u_l^2+G_j H(u).
\]
At either end prescribe \(D_{jl}=-2he\) for every \(l\), using the
corresponding switch tangent, and \(G_j=0\). On the reference flights
of lengths \(L_j\) we require
\[
 D_{jl}\cdot v_j<0,\qquad \sum_j L_jD_{jl}\cdot v_j=-2a_l,
 \qquad \sum_j L_jG_j\cdot v_j=1 .
\]

For each coefficient separately, decompose it as
\(-\kappa_jv_j+W_j\gamma_j\). Its change at an internal turn must
be parallel to \(n_j=v_j-v_{j-1}\). Reflecting the preceding
coefficient across \(n_j^\perp\) preserves its tangential projection
and gives \(-\kappa_{j-1}v_j+W_j\gamma_{j-1}\). Matching is thus
equivalent to
\[
 \gamma_j=\gamma_{j-1}+(\kappa_{j-1}-\kappa_j)T_j,
 \qquad T_j=W_j^{\mathsf T}n_j/(v_j\cdot n_j).
\]
Only the one or two columns in the space of this block occur in the
\(T_j\)'s or the prescribed end coefficients. Work just in these
coordinates. Varying an internal \(\kappa_j\) changes the terminal
\(\gamma\) and total radial weight \(\sum L_j\kappa_j\) by the column
\[
 (T_{j+1}-T_j,L_j).
\]

\paragraph{Rank and positivity.}\label{sec:rank}
Use only the columns of the edges replacing the second side, and
multiply their top rows by \(\theta\). The scaled \(\theta T_j\)'s
at the intervening small turns span the active transverse space in
the limit. Indeed, the limiting normals after division by \(\theta\)
span it, and pulling each back through preceding reflections only
adds combinations of earlier normals. The reflection at the turn
itself changes the sign. Finally \(v_j\cdot n_j=|n_j|^2/2\) supplies
nonzero limiting scale factors. At the two flanking turns
\(\theta T_j\to0\). Hence the limiting differences span by telescoping,
and their sum is zero. The sum of the bottom entries tends to one.
The scaled matrix therefore has full row rank in the limit, with a
bounded right inverse for small \(\theta\) obtained from a fixed minor.

For \(D_{jl}\) start with all \(\kappa_j=k\), as required at the ends
by \(2hc=k\). The scaled terminal mismatch tends to zero. If the
original block had \(n_0\) sides, the missing radial weight tends to
\(2a_l-n_0 k>0\), since \(M_l\le 2\nu-1\) and \(n_0\le4\).
Add this limiting amount to \emph{each} coefficient on the replaced
side. By the column sum just computed, the remaining scaled mismatch
tends to zero in every row. Correct it by the bounded right inverse.
All \(\kappa_j\) remain strictly positive. For \(G_j\) use zero end
data and total radial weight \(-1\) in the same system, without a sign
condition. Since \(H\) vanishes through degree two, each patch is
immersed and positively curved at zero. Its block contributes
\[
 \sum_j L_j p_j\cdot v_j=\sum_j L_j-\sum_l a_l u_l^2+H(u).
\]

\subsection{Cylindrical switches and cancellation}\label{sec:switch}

Write \(s=1+z_i,t=t_i\), and take \(\sigma=-1\) at \(A_i\), \(+1\) at \(B_i\). Set
\(U=s-\sigma t,\ V=s+\sigma t\). Subtract from both momenta the common term
\[
 2r\sum_{l\ne i} u_l W_l-he\sum_{l\ne i}u_l^2,
\]
where \(W_l\) denotes column \(l\) of the local frame. The remaining
planar vectors are values of \(P(x)=(c+hx(1-x))e+b(1-2x)w\), with
input and output \(s,t\) at \(A_i\) and \(1+t,1-s\) at \(B_i\). Thus the jump
equals \(V[\sigma h(U-1)e-2bw]\). At the switch of reference position \(Q\) use
\[
 f(U)=\frac{A_*}{6}(U^3-3U+2),\quad
 X=Q+\frac{\sigma f'(U)}h e+\frac{(U-1)f'(U)-f(U)}{2b}w+\zeta,
 \quad \zeta\perp e,w .
\]
The bracketed vector has support \(f\) on \(X-Q\) and annihilates its derivative.
The tangential speed at \(U=1\) has magnitude \(A_*/h\). The graph has positive
inward second derivative \(h^2/(2bA_*)\) there. The two changes of action have sum
\[
 (s-t)f(s+t)+(s+t)f(s-t)
 =A_*\left(t^2+z_i^2+\frac{4z_i^3+z_i^4-t^4}{3}\right).
\]
Over each interval of use the weights \(a_l\) sum to \(A_*\).
In \eqref{eq:interval} only the two end switches contribute support
derivatives, one of type \(A_l\) and one of type \(B_l\), in either
order. Their sum cancels the derivative of the reference action by
the displayed identity. The free projection of momentum is exactly
the common linear term in the other columns. Thus all the hypotheses
of Section~\ref{sec:positions} hold, even with the extra two switches.
After both completions the family is open, and the first \(A_1\)
site is visited only once. The two starting counts differ by nine,
so adjoining even increments gives the asserted periods.

\subsection{Forty-four flights in dimension three}\label{sec:explicit}

For this separate example take \(m=2\) and use the order
\(A_1,A_2,B_1,B_2\), so each label occurs in exactly two blocks.
Use four sides per block and vary two lengths to close the polygon.
Write \(R_u\) for planar rotation
through \(2\arctan u\), \(X=(1,0,0)\), \(Z=(0,0,1)\). Use \(c=99/101,b=20/101\) and
the same formulas for \(r,h,k\) as above. Here take \(A_*=5k\), so
\(a_l=5k/2\) for every label. Equivalently, divide \(H\) by \(5k/2\)
and multiply \(G_j\) by that factor, as in the exact calculation.
Take the four switch tangents in order
\[
 X,\quad R_{1/139}JX,\quad -R_{-1/107}X,\quad -R_{1/83}JX .
\]
For successive tangents \(e,f\) use the four directions
\[
 ce+bJe,\quad R_{3/10}e,\quad R_{8/15}e,\quad cf-bJf .
\]
Start all lengths at one. If \(E\) is the sum of those sixteen unit vectors and
\(v,w\) are the third directions in the first two blocks, replace their lengths by
\[
 1-\det(E,w)/\det(v,w),\qquad 1-\det(v,E)/\det(v,w)
\]
respectively. Both lie in \((4/5,6/5)\). Replace each second side as in
Section~\ref{sec:bend} with \(\tan(\theta/2)=1/1000\). The quarter-turn group has
signs \(+,-,+\) when starting in coordinate 1, the opposite when starting in
coordinate 2. If \(p\) is the outgoing sign exponent in \(D^p U_i\), prefix \(1-p\)
ordinary turns. Suffix one ordinary turn when ending in coordinate 1, zero
otherwise. There is an ordinary turn entering the chain and two leaving it. Use
radial columns \(1,2,n-1\) with block numbering \(0,\ldots,n\).

The sign exponents \(p\) at \(A_1,A_2,B_1,B_2\) are \(1,0,0,1\).
The three double turns in each block add six flights. With the
ordinary turns the block sizes are \(10,12,11,11\), totaling \(44\). The function
\texttt{bounded()} performs the closure, support, frame, coefficient and
curvature tests in \(\mathbb Q(\sqrt2)\). The \(44\cdot43=1892\) strict
inequalities place every other vertex on the inner side of each
supporting plane. The \(\binom{44}{2}=946\) direction tests exclude
parallel flights. Neither test addresses self-intersection of the
spatial polygon. Convexity and transversality give first boundary
hits as in Section~\ref{sec:table}. The program also checks
\(D_j\cdot v_j<-k/2\). For an independent check it solves the position
equations at zero and at \((t_1,t_2,z_1,z_2)=10^{-10}(1,-2,3,-4)\). Summing the
rows along a block first fixes the free switch coordinate at its end. Propagating
the projected coordinates along the block then gives every flat position and checks
both terminal rows. Openness follows from the constant action and
Lemma~\ref{lem:positions}.

\section{Repeated visits on a convex table}\label{sec:geometry}

For Theorem~\ref{thm:smooth}, shrinking the caps as in
Section~\ref{sec:convexlimit} would cost powers of the inverse cap
radius in higher derivatives. Instead, a small change on a fixed
patch will be used many times. We call a traversal of an auxiliary
even polygon a \emph{lap}. Each lap begins and ends near a designated
vertex of a main polygon. The difficulty is to fit all repetitions
on one convex boundary while leaving room for the changes of frame
from Section~\ref{sec:bend}. We first construct a limiting configuration with
strict inequalities between different sites, then separate the visits at each
insertion.

\subsection{A main polygon and auxiliary polygons}\label{sec:grid}

Choose \(\nu=m\) or \(m+1\). On the main \(P\)-gon designate
\(B_*=2\nu(2m+2)\) sites at indices
\(j=sM,\ 0\le s<B_*\). Every \((2m+2)\)-nd site starting at zero is a switch. The
other designated sites are called marks. There are \(2m+1\) marks between switches.
Leave a long unused part of the polygon after the last site. Set
\[
 \begin{gathered}
 M=1024(B_*+2),\quad L=M/8,\quad \lambda=L+1/(M+1),\quad H=L\lambda,\\
 P=100(\lfloor H\rfloor+B_*M+1)+1,\qquad K=P+1 .
 \end{gathered}
\]
Here \(P\) is odd, \(K\) even. All vertices now lie on the unit circle. Use angular
units \(\epsilon=2\pi/(PK)\). Start the main polygon at angles \(jK\) in these
units. At a mark \(a\) take an additional polygon with angles \(aK+lP\), \(0\le
l<K\), based at that mark. Call these the lap polygons. Coprimality gives just one
common vertex of a lap polygon and the original main polygon, namely its base.
Different lap polygons have disjoint vertex sets. Interior edge crossings are
permitted. A lap polygon has a slightly smaller step than the main polygon.

We record the support test. At a circle point of angle \(u\), let the incoming and
outgoing angular steps be \(d_-,d_+\) (in the same units). For unit circular flight
directions the outward jump normal has angle \(u+(d_+-d_-)/4\). This follows by
bisecting the two flight directions and taking the outward perpendicular. A normal
with bias \(b_0\) from the radius strictly supports all the other points if its
bias towards either neighbor is smaller than half the corresponding angular gap.
This follows from the cosine formula for projection on the normal. In particular a
radial normal strictly supports all distinct circle points.

At each base we use three types of turns. The incoming main edge turns into the
first lap edge, the incoming last lap edge turns into the first lap edge on
ordinary returns, and the incoming last lap edge turns into the outgoing main edge
on departure. The respective normal biases are \(-1/4,0,1/4\). All other sites are
strictly supported since a different lap grid has distance at least \(M\) from that
base, modulo the grid spacing \(P\).

\subsection{Clearing a side for each change of frame}\label{sec:gap}

A straight main chord can have lap vertices outside it. We clear a particular gap
in each interval of sites, including after the last one. This step ensures the
inward limiting normals of the spatial replacement are valid.

For the interval starting at \(sM\) let \(j=sM+M/2\). Modify angles \(iK\) of the
main polygon to \(iK+\delta_i\) around this gap. Put
\[
 \delta_j=H/4,\qquad \delta_{j-h}=(L+1-h)\lambda\quad(1\le h\le L+1),
 \qquad \delta_{j+1+h}=-\delta_{j-h}\quad(0\le h\le L+1).
\]
All other offsets vanish. The affected sets are disjoint and avoid sites and their
neighbors. The inequalities
\[
 \lambda<M/4,\qquad H>8B_*M,\qquad P>100H
\]
follow immediately. A nonzero offset is nonintegral, hence misses every lap grid.
Near index \(i\) in these intervals, a lap with mark \(a\) has angular positions
\(iK+(a-i)+nP\), \(n\in\mathbb Z\), with \(|a-i|\le B_*M\). In particular there is no
point between \(jK+H/4\) and \((j+1)K-H/4\) from any lap. The chord of this gap
strictly supports the other vertices by the circle geometry.

For completeness, check the main jump normals too. Four times their bias is the
second difference of the offset. On a ramp it is zero except at the start, the peak
and the gap endpoint, and symmetrically on the other side.

\begin{itemize}
\item At the start the absolute second difference is \(\lambda\). Every mark is
over \(M/4\) indices away, and the main neighbors are farther still in angular
units.
\item At the peak it is \(3H/4+\lambda<2(H-B_*M)\). All other sites are at distance
at least \(H-B_*M\).
\item At the left gap endpoint the second difference is \(H/4\), pointing right
into the cleared gap. At the right endpoint it points left with the same magnitude.
The gap has size \(K-H/2\).
\end{itemize}

These are strict support inequalities. Away from the bases all lap normals remain
radial. Main edge directions are distinct modulo sign, since initially the
separation modulo \(\pi\) is at least \(K/2\) units and each change is at most
\(H\).

Here is a deterministic perturbation avoiding antipodes. All current angles in
these units are multiples of \(d_0=1/[4(M+1)]\). Enumerate all nonbase lap vertices
globally by distinct positive integers \(h\), and add \(d_0\,2^{-h}/100\) to the
angle of vertex \(h\). This does not change any mark. Before perturbation the gaps
between distinct sites are at least \(d_0\). The differences between half-gaps and
absolute biases on the relevant side, when positive, are at least \(d_0/4\), since
biases are quarter differences of angle steps. The perturbations of gaps and biases
are each below \(d_0/50\). All strict tests, the three-way normal order and the
empty gap for a bend therefore persist. Lap edge directions have small positive
successive turns, and each lap perimeter exceeds one, for instance by taking the
two vertices initially diametrically opposite.

Parallel chords have equal endpoint angle sums modulo the full circle. Each lap
edge has a nonempty set of perturbed endpoints and these sets are different for
different edges, since \(K\ge4\) and only the base is fixed. Finite sums of
distinct powers of two with these negative exponents are unique. The endpoint sum
increments are less than \(d_0/50\), so they break all previous ties without
introducing any new one, including with main edges. The number of centers and the
minimum angular separation are
independent of the repetition parameter \(N\).

The switches retain the equal incoming and outgoing steps \(2\pi/P\). Write
\(\beta=\pi/P\). Between every two consecutive sites use the cleared side for a
change of frame as in Section~\ref{sec:bend}. The last such change may be followed
by the long unused stretch. Its planar reflections only affect the parity. Fix the
small positive bending angles, independently of \(N\), after the perturbations. The
support margins against all other sites persist. Endpoints and neighboring main
edges at switches and marks are left untouched.

\subsection{Separating the entrance, returns and exit}\label{sec:drift}

Consider one lap with base \(C\), unit reference momentum centers
\(v_0,\ldots,v_{K-1}\) in cyclic order, and ordinary inward normal \(v_0-v_{K-1}\)
there. For this section allow actual central flight directions arbitrarily close to
the \(v_j\), keeping \(v_0,v_{K-1}\) unchanged. They stay planar. At other lap
vertices the flat normals are always \(v_j-v_{j-1}\), even if the actual flight
directions tilt. Draw the ordinary return line through \(C\) with positive unit
tangent \(T\) in the counterclockwise sense. For \(n\) laps choose
\[
 C_-=C-\tau T,\qquad C_+=C+\tau T,\qquad 0<\tau=\tau_N\longrightarrow0 .
\]
Connect the preceding main vertex to \(C_-\) and \(C_+\) to the next main vertex.
Use the new corresponding unit directions as spherical momentum centers on those
main edges. In particular those centers converge to their old values. Entry and
exit use their own jump normals. At the limit the outward entry normal has
negative product with \(T\) and the exit normal positive product, by the strict
angular order. Thus their planes strictly support all other points of this base
interval from the two ends for large \(N\).

The ordinary return plane also contains \(C_-\) and \(C_+\).
To retain three different supporting planes after smoothing, we must
separate the first and last contacts from the ordinary return plane
(Figure~\ref{fig:base}).

Move both endpoints a distance \(\eta>0\) \emph{inwards} perpendicular to the
ordinary line, keeping the same tangent coordinates. Keep the first and last lap
directions fixed and continue the two main edges to the moved endpoints. On the
ordinary line record the \emph{virtual} start of the first ray, obtained by extending it
backwards, and the virtual end of the last ray, by extending it forwards. Their
coordinates \(u_-,u_+\) tend to \(-\tau,\tau\) as \(\eta\to0\). First perform the
construction below at \(\eta=0\). For each finite \(N\) then choose \(\eta>0\) so
small that all strict inequalities at entry, exit and other sites persist,
\(u_-<u_+\), and only a short positive length of the two virtual flights is
removed. This also makes the ordinary plane support both endpoints strictly. The
virtual points are not impacts. This adjustment can be made with
\(\eta_N<\tau_N^2\).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.13cm,y=1.13cm,>=Stealth,font=\small,
   line cap=round,line join=round]
 \draw[black!55,densely dashed] (-4.68,0)--(4.68,0);
 \draw[black!45,densely dotted] (-3.2,0)--(-3.2,.55) (3.2,0)--(3.2,.55);
 \draw[black,thick] (-4.58,1.24)--(-2.52,.21)
   (-1.9,0)--(1.9,0) (2.52,.21)--(4.58,1.24);
 \draw[black!45] (-3.2,-.06)--(-3.2,.06) (3.2,-.06)--(3.2,.06);
 \draw[ochre,thick,dashed] (-4,0)--(-3.2,.55) (3.2,.55)--(4,0);
 \draw[ink,thick,->] (-4.16,2.04)--(-3.2,.55)--(-1.35,1.822);
 \draw[ink,thick,->] (1.35,1.822)--(3.2,.55)--(4.16,2.04);
 \foreach \u in {-1.35,0,1.35}{
   \draw[ink,thick,->] (\u-.58,.399)--(\u,0)--(\u+.58,.399);
   \fill (\u,0) circle (1.35pt);
 }
 \foreach \u/\lab in {-4/{u_-},4/{u_+}}{
    \draw[ochre,fill=white,thick] (\u,0) circle (1.8pt);
    \node[below,ochre] at (\u,-.06) {$\lab$};
 }
 \foreach \u/\lab in {-3.2/{-\tau},3.2/{\tau}}{
    \fill (\u,.55) circle (1.6pt);
    \node[below] at (\u,-.06) {$\lab$};
 }
 \node[ink] at (0,1.7) {interior};
 \node[below] at (0,-.06) {ordinary returns};
 \node[above] at (-3,1.08) {entry};
 \node[above] at (3,1.08) {exit};
\end{tikzpicture}
\caption{One base in the plane of the laps, with the inward shift
exaggerated. Filled dots are actual contacts. The dashed extensions
meet the return line at the two virtual coordinates \(u_-,u_+\).
The entrance and exit use different supporting lines.}
\label{fig:base}
\end{figure}

To produce the required drift, start on the ordinary line at coordinate \(u\),
intersect the other lap lines successively along the fixed actual velocities, and
return to the ordinary line. Use initially the lines through the chosen lap sites.
Shift just one intermediate line by a signed distance \(h_0\). The map is affine,
\[
 u\longmapsto A u+b_0+B_0 h_0 .
\]
Each intersection is an affine projection. In consistently oriented tangent
coordinates on consecutive lines with unit tangents \(T_j,T_{j+1}\),
projection along the actual ray \(v\) has derivative
\[
   \frac{\det(T_j,v)}{\det(T_{j+1},v)}<0.
\]
Indeed the ray enters at one end and exits at the other. Thus \(A>0\) by evenness. Also
\(B_0\ne0\), because changing that line moves the hit along the incoming ray, which
is not parallel to the next ray. Projection onto the next line is then nonzero and
the remaining maps are nonsingular. At the limit \(b_0=0,A=1\). The latter follows
by multiplying the signed projection ratios, since the normal speeds at each
ordinary Euclidean reflection agree in magnitude. Hence \(B_0\) stays bounded away
from zero.

Choose \(h_0\) by
\[
 b_0+B_0h_0=\frac{u_+-A^n u_-}{1+A+\cdots+A^{n-1}} .
\]
This puts the \(n\)-th virtual return exactly at \(u_+\). Consecutive differences
are a geometric progression of ratio \(A>0\), so the intermediate returns are
strictly increasing. Their spacing has no positive lower bound uniform
in \(N\). For each fixed \(N\) we use the same formula to adjust \(h_0\)
as the cutback \(\eta\) increases from zero. The right side is
\(O(\tau+\eta)\) since the denominator is at
least \(1\) and at least \(A^{n-1}\), and \(A\) stays bounded. Thus \(h_0\to0\).
Every lap starts in the indicated small interval, so all its other intersections
stay uniformly close to the chosen lap sites, independently of the number of laps.
Their lengths tend uniformly to the positive limiting lengths. At the same phase on
different laps the points are distinct by nonsingular projection. On each other
repeated wall all these visits use the very same plane. All inequalities between
different sites follow by the limiting strict margins, including those for the
spatial bends. The endpoint adjustment separates the three planes at each base.
This proves the exact convex realization conditions in Section~\ref{sec:table}.

At each mark we changed only the two adjacent main flights.
Neighboring flat normals are recomputed from their momentum differences. Those
turns remain planar, so the sign rules in the frames and the unchanged switch
angles persist. All supports involving different limiting sites are open
conditions. The bending construction is independent of \(\tau_N,\eta_N\).

\section{Smooth approximation and exact return}\label{sec:approx}

\subsection{Switches on the sphere}\label{sec:circular}

We now prescribe the dual patches on this configuration. The
integer \(N\) will tend to infinity. In each block we use the first
\(m\) marks to change the momentum coordinates, the middle mark to
accumulate a prescribed action in \(N^2\) laps, and the last \(m\)
marks to restore the coordinates. Only \(N\) laps at each of the
other marks are needed. We compute first how much action the
switches contribute.

Use cyclic order \(A_1,B_1,\ldots,A_m,B_m\), appending another
\(A_1,B_1\) for \(\nu=m+1\), with the same variables at distinct sites.
In block \(A_i B_i\) use
\(Z=(Z_1,\ldots,Z_m)\) with coordinate \(i\) replaced by \(T_i\);
in the block following each \(B_i\) use \(Z\). At each switch of the pair put
\[
 \rho_i=\sqrt{1-\sum_{l\ne i} Z_l^2},\qquad
 t=\tfrac12\arcsin(T_i/\rho_i),\quad z=\tfrac12\arcsin(Z_i/\rho_i),\quad s=\beta+z.
\]
In the tangent and inward frame \(e,w=Je\) let
\(P(u)=\cos(\beta-2u)e+\sin(\beta-2u)w\). The planar inputs and outputs are
\(P(s),P(t)\) at \(A_i\), \(P(\beta+t),P(\beta-s)\) at \(B_i\). Multiply by
\(\rho_i\) and add the common complementary vector \(\sum_{l\ne i} Z_l w_l\). This
is exactly \(S_{v,W}(u)\) from Section~\ref{sec:bend} with planar column \(-Jv\) on
both incoming sides and on departure from \(A_i\), \(+Jv\) on departure from
\(B_i\). Indeed the sine component in the moving frame is the active coordinate up
to sign and the radial component is \(\sqrt{1-|u|^2}\). Use the frame convention of
Section~\ref{sec:bend} to choose the common complementary columns.

With \(\sigma=-1\) at \(A_i\), \(\sigma=1\) at \(B_i\) and \(U=s-\sigma
t,V=s+\sigma t\), the jump equals \(2\rho_i\sin V\,n(U)\), where
\[
 n(U)=\sigma\sin(U-\beta)e-\cos(U-\beta)w,\qquad
 f(U)=\tfrac12[\cos\beta\sin(U-\beta)-(U-\beta)\cos U].
\]
We have \(f(\beta)=f'(\beta)=0,\ f+f''=\sin U\). Choose
\[
 \lambda_0=1/(100m^2),\qquad
 X=Q+N^2\lambda_0(f n+f'n')+\zeta,\qquad \zeta\perp e,w .
\]
The planar derivative is \(N^2\lambda_0\sin U\,n'\). This is a locally strictly
convex plane curve with outward normal \(n\). Its radius of curvature is positive
near the center even for the small fixed angle \(\beta\).

The two support contributions sum to \(N^2\lambda_0\rho_i\,\mathcal H(t,s)\), where
\[
 \mathcal H=2\sin(s-t) f(s+t)+2\sin(s+t) f(s-t).
\]
The mixed derivative vanishes because \(f+f''=\sin U\). Both first derivatives
vanish at \((0,\beta)\), and both pure second derivatives there are
\(4\sin^2\beta\). Write \(D_1(t)=\mathcal H(t,\beta), D_2(z)=\mathcal
H(0,\beta+z)\), so \(\mathcal H(t,s)=D_1(t)+D_2(z)\).

\paragraph{Allocating the switch action.}
After each occurrence of \(B_i\), let \(g\) count the intervening
pairs before the next \(A_i\); thus \(0\le g\le\nu-1\). Write
\(A_j\) for the switch immediately following this \(B_i\), possibly
with \(j=i\). With \(b=\sin\beta\), \(\epsilon_0=b^2/(4\nu)\), prescribe
the following deficits on the reference displacements, in units of
\(N^2\):
\[
\begin{aligned}
 A_i B_i:\quad D(u)&=\lambda_0\left(\rho_i D_1(t)+\epsilon_0\sum_{l\ne i}Z_l^2\right),\\
 B_i A_j:\quad D(Z)&=\lambda_0\left(\rho_i D_2(z)+\epsilon_0\sum_{l\ne i}Z_l^2
                              -2g\epsilon_0 Z_i^2\right).
\end{aligned}
\]
Both depend only on their own tuples. Both vanish with their first
derivatives at zero. The Hessians there are diagonal, with entries
\(2\lambda_0\epsilon_0\) off coordinate \(i\), and in coordinate \(i\)
respectively \(\lambda_0 b^2\) and \(\lambda_0(b^2-4g\epsilon_0)\).
All entries are positive and at most \(\lambda_0 b^2\).

To check \eqref{eq:interval}, the free projection at each switch is
the common linear complementary term. For \(T_i\) the interval is
just \(A_i B_i\), and differentiating the two switch contributions
leaves only the derivative of \(\lambda_0\rho_i D_1(t)\) in these
units. For \(Z_i\) the two ends, \(B_i\) and the next \(A_i\), give
the derivative of \(\lambda_0\rho_i D_2(z)\), since \(\rho_i,t\)
are independent of \(Z_i\). Each intervening pair contributes the
derivative of its full switch action, accounted for by its two
successive deficits. There are \(2g\) intervening blocks, each
adding \(\lambda_0\epsilon_0 Z_i^2\); the negative term on the
initial block cancels them exactly. Thus every required interval
sum vanishes once these deficits are realized. This explains the
small quadratic terms: they make each Hessian positive without
transferring action between separate visits of a label.

\subsection{Fractional iterates in one coordinate}\label{sec:roots}

In a block use the middle mark for the central laps. Denote the perimeter of its
chosen limiting lap by \(L_*>1\). We want a map \(\phi\) satisfying
\[
 D(u)=L_*(1-\sqrt{1-|\phi(u)|^2}).
\]
Put \(G=2D/L_*-(D/L_*)^2\) and
\[
 C(u)=\int_0^1(1-t)D^2G(tu)\,dt,\qquad \phi(u)=C(u)^{1/2}u .
\]
Taylor's formula yields \(C(0)=\mathrm{Hess}\,D(0)/L_*\) and \(|\phi(u)|^2=G(u)\),
proving the identity near zero. The positive square root depends analytically on
the matrix since the linearization of squaring at a positive matrix multiplies
entries in an eigenbasis by positive eigenvalue sums. By the Hessian computation
\(A=D\phi(0)\) is diagonal with entries in \((0,1)\), since \(L_*>1\) and the
largest deficit Hessian entry is at most \(\lambda_0 b^2\).

At a mark other than the middle one, all laps change the same coordinate. To
respect that order, factor \(\phi\) into coordinate maps first and take a separate
root of each factor.

Let \(G_l(u)\) use the first \(l\) outputs of \(\phi\) and the remaining inputs,
with \(G_0=I\). Because \(A\) is diagonal with entries \(0<a_l<1\) in the standard
basis, these are local diffeomorphisms. Then \(F_l=G_lG_{l-1}^{-1}\) fixes all
coordinates except \(l\). Write its changed component \(f_l(x,y)\) with \(x=u_l\)
and \(y\) the remaining variables. There is an analytic fixed point \(x_0(y)\) by
the implicit function theorem, since \(f_{l,x}(0,0)=a_l<1\). Translate this fixed
point to zero and write the translated germ as \(b(y)x+O(x^2)\). Here \(b(0)=a_l\).
On small complex parameter balls choose constants
\[
 0<b_-<|b(y)|<c_1<1,\qquad c_1^2<b_- .
\]
These choices are possible since \(a_l^2<a_l\). Shrink the \(x\)-disk so the
translated map contracts by \(c_1\). If \(g_y\) denotes the translated map, the
consecutive differences of \(b(y)^{-j}g_y^{\circ j}(x)\) are bounded by \(C
b_-^{-1}(c_1^2/b_-)^j|x|^2\), by applying \(g_y(v)-b(y)v=O(v^2)\) at the \(j\)-th
iterate. The jointly holomorphic limit has \(x\)-derivative one at zero and
conjugates \(g_y\) to multiplication by \(b(y)\) by index shift. It is real on real
inputs. Take the branch positive for real inputs of \(b(y)^\tau\) and conjugate it
back, undoing the translation. This constructs maps \(F_l^\tau\) for
\(-1\le\tau\le1\) on smaller common neighborhoods, fixing zero, with the group
identity wherever composed locally. They are smooth in \(\tau\) and have uniform
derivative bounds there. In particular \(F_l^{\pm1/N}\to I\) smoothly. The
derivative at zero of each fractional power is diagonal since \(D_y f_l(0,0)=0\)
implies \(D_y x_0(0)=0\).

Use the first \(m\) marks in order for \(N\) laps each, the \(l\)-th performing
\(F_l^{1/N}\) per lap. At the middle mark perform \(N^2\) laps with no coordinate
change. At the last \(m\) marks use the inverse changes in reverse coordinate
order, each for \(N\) laps, with its own momentum centers. The tuple entering the
central laps is exactly \(\xi=\phi(u)\), and the tuple at the block exit is \(u\).
All partial compositions are uniformly bounded in every derivative on a common
smaller ball, since only finitely many fractional powers with \(|\tau|\le1\) have
to be composed after collecting consecutive laps of a mark.

\subsection{One change of coordinate per lap}\label{sec:lap}

At a mark changing coordinate \(l\), arrange the frame of the first lap edge to
have its \(l\)-th column \(Jv_0\), with the other columns perpendicular to the main
plane. The incoming main edge then has column \(-Jv_{\rm in}\), and after the \(K\)
lap turns the same first frame would be recovered, since \(K\) is even. At exit the
new main edge has column \(+Jv_{\rm out}\). To see the count, from the first lap
edge to the outgoing main edge on the last lap there are \(K-1\) internal
reflections and one exit reflection. All planar turns reverse the sign of a
left-normal column in the moving basis. The intervening frame changes are exactly
those already provided by Section~\ref{sec:bend}. For the middle mark take
coordinate 1 in the plane.

For \(\Psi=F_l^{\pm1/N}\), write \(P=S_{v_0,W_0}(u)\), \(P'=S_{v_2,W_2}(\Psi(u))\),
with \(W_2\) the ordinarily transported frame. These momenta have the same
projection \(y\) perpendicular to the plane. Choose the patch on the second flight
as \(p_*=y+x\) with \(x\) planar, solving
\[
 x\cdot J(v_1-v_0)=(P-y)\cdot J(v_1-v_0),\qquad
 x\cdot J(v_2-v_1)=(P'-y)\cdot J(v_2-v_1).
\]
The two successive differences \(v_1-v_0,v_2-v_1\) are independent, so the system
has a unique solution, with \(p_*(0)=v_1\). Its full tangential matching includes
the unchanged complementary projection. At \(\Psi=I\) it gives the spherical patch
in the first reflected frame. Thus these are smooth perturbations tending to zero
in each derivative on a fixed chart, using the input of that individual lap as
coordinate. At zero the complementary columns are unchanged and purely
perpendicular, since \(D\Psi(0)\) is diagonal. Consequently the central velocity
normal is planar and tends to \(v_1\), as required in Section~\ref{sec:drift}. All
remaining ordinary reflections carry the changed tuple unchanged in the transported
frames. Each visit uses the same graph. We use a distinct patch for the inverse change.

\subsection{The action of the auxiliary flights}\label{sec:correction}

After fixing the grids, perturbations, bends, limiting perimeters and
coordinate maps \(\phi,F_l\), we choose for each large \(N\), in order,
the roots \(F_l^{\pm1/N}\) and central lap velocities, the drift and
end cutbacks, the action correction with vanishing first jet, and
finally the open neighborhood of outgoing states.
In Section~\ref{sec:geometry} we take \(n=N\) or \(N^2\) as appropriate.
The central mark initially uses entirely spherical momenta. Give each flight its
actual length \(L_j\) and direction \(v_j^{\rm act}\). The deficit on the reference
displacements of a set of flights is
\[
 \sum_j L_j v_j^{\rm act}\cdot(p_j(0)-p_j(u)).
\]
Write \(E_{\rm aux}\) for the deficit of all flights in the block outside the
middle mark. The number of such flights is \(O(N)\) with the limiting polygons fixed. The
lengths are uniformly bounded and the partial composition estimates give \(\|E_{\rm
aux}\|_{C^k}=O_k(N)\) for every fixed \(k\). Its value and derivative at zero
vanish by using the actual normals. If \(L_{\rm mid}\) is the total length on the
middle mark, then \(L_{\rm mid}/N^2\to L_*\) by uniform convergence of the laps.
Its uncorrected deficit is \(L_{\rm mid} D(u)/L_*\). The excess to remove is
\[
 E(u)=E_{\rm aux}(u)+(L_{\rm mid}/L_*-N^2)D(u).
\]
It vanishes to first order and is \(o(N^2)\) in each fixed \(C^k\) norm.

Write \(n_j=v_j-v_{j-1}\) for the first three internal turns of the middle lap.
Take \(a_0=\det(n_2,n_3)>0,\ b_0=-\det(n_1,n_2)<0\) in the oriented plane. These
signs hold for the slightly perturbed regular polygon. Let \(\ell_j\) be the sum of
the lengths on edge \(j\) over all middle laps. Alter the spherical patches at
\(v_1,v_2\) by adding, respectively,
\[
 a_0 n_1\psi(\xi),\quad b_0 n_3\psi(\xi),\qquad
 \psi(\xi)=\frac{E(\phi^{-1}(\xi))}
 {\ell_1 a_0\,v_1\cdot n_1+\ell_2 b_0\,v_2\cdot n_3}.
\]
The denominator is bounded below by a positive constant times \(N^2\), since
\(v_1\cdot n_1>0,\ v_2\cdot n_3<0\). The identity
\(a_0n_1-b_0n_3=\det(n_1,n_3)n_2\) preserves all three flat laws in the full space.
The same correction is used at every visit. Its zero first jet keeps the reference
normals and lengths fixed. It tends smoothly to zero and increases the action by
exactly \(E(u)\). The whole block now has deficit \(N^2 D(u)\).

All altered caps have fixed, pairwise separated centers modulo sign and intrinsic
charts tending smoothly to spherical charts. The finitely many moving centers on
the adjoining main edges stay in regions left spherical. Section~\ref{sec:dualbody}
supplies one centrally symmetric, positively curved dual body for each sufficiently large \(N\). The
interval identities now give all the dependencies in
Section~\ref{sec:positions} with the original variables
\((T_i,Z_i)\). The reference directions there are
\(v_j^{\rm act}\). The spherical labels \(v_j\) here specify the
centers of the momentum patches. At a flat the projections of the
momentum derivatives onto the wall agree even when partial
compositions have nonorthogonal derivatives. The end charts are precisely the
original spherical ones. Every contact is a transverse first hit on the convex
table of Section~\ref{sec:table}. Each switch has its own unique neighborhood. If
\(q_0\) is the number of main flights after the side replacements,
the least period is
\[
 q_N=q_0+2\nu K(2mN+N^2).
\]

\subsection{One norm for all large periods}\label{sec:filling}

The main count \(q_0\) has parity \(\nu\). In consistently oriented
transverse bases each flat turn reverses orientation. At the switches
the frame orientation is unchanged at \(A_i\) and reversed at \(B_i\).
Multiplication around the circuit gives \((-1)^{q_0-2\nu+\nu}=1\),
since each lap contributes an even number of turns. Here one uses
the spherical transport of the reference centers before changing
the patches.

Prepare one configuration for each parity. In making the replacements
of Section~\ref{sec:gap}, prefix four ordinary small planar turns to
the chain on one cleared side, using the centering and weights of
Section~\ref{sec:chain}. If no chain was needed there, use just
these four turns. They preserve the prescribed frame product. Include
them in \(q_0\) and in the action calculation from the outset.

The support perturbations are \(O_k(N^{-1})\) in each fixed \(C^k\). Take
\(\tau_N=1/N\) in Section~\ref{sec:drift}. The fractional iterates
differ from the identity by \(O_k(1/N)\) by smooth dependence on
the exponent. On the middle laps the velocities are unchanged, so
\(A=1,b_0=0\) there in the drift formula, and the line shift and
all deviations of individual lengths are \(O(1/N)\). Hence
\(L_{\rm mid}=N^2L_*+O(N)\), so \(E=O_k(N)\) and
\(\psi=O_k(1/N)\). Normal inversion on fixed caps preserves these
rates by smooth implicit differentiation, using higher fixed
derivatives if needed. All moving centers are within \(O(1/N)\)
of their limits.

Rotate one configuration so that the two finite sets of limiting
normal centers, including the spherical ones, are disjoint modulo
sign. Each forbidden coincidence excludes only a closed set of
rotations with empty interior. Use fixed disjoint caps for the two
sets and add both support perturbations to one. This gives a single
norm with the same estimates. In particular, the dual body remains
spherical on neighborhoods of the five successive directions
\(w_0,\ldots,w_4\) of each planar prefix.

We can now add any even number of flights without changing this
norm. Insert \(2h\) new planar directions between \(w_1\) and \(w_2\), in
increasing angular order arbitrarily close to \(w_1\). Give them
positive lengths of sufficiently small total sum. Adjust the old
lengths at \(w_1,w_2,w_3\) to keep both the displacement and the total
length of the prefix fixed. This is possible with positive lengths:
the three columns \((1,w_i)\) are independent since a line meets the
unit circle at most twice. The first and last directions are
unchanged. Each ordinary turn acts by \(D\) in the moving bases, so
the end frame is unchanged too. On every spherical flight in this
prefix the projection of the momentum on its reference direction is
\(\sqrt{1-|u|^2}\) for the same tuple \(u\). Thus preserving total length
preserves the entire contribution to \eqref{eq:interval}, not just
its value at zero. No action correction has to be recomputed.

The new turns still have pairwise acute inward normals with all
turns inside the chain, by the limiting directions in
Section~\ref{sec:chain}. Their planes strictly support the other
chain vertices by the same projection argument. Against sites off
the chain the cleared side gives a strict limiting margin: the new
sites tend to the old turn from \(w_1\) to \(w_2\) as the added lengths
vanish, and the new normals, normalized, approach the inward normal
of the cleared side as the bending angle tends to zero. The
endpoint planes still have strict support by transversality.
Thus, choosing the bend small first, we can complete the table
afresh for each finite \(h\). The switch with a unique visit still
gives least period. No uniform incidence angle is needed.

Both initial counts \(q_N\) are at most \(C_d N^2\) for a fixed
\(C_d\). For large \(Q\) take \(N=\lfloor\sqrt{Q/C_d}\rfloor\). The
two counts and their even increments cover every \(q\ge Q\), and
the bound on the norm is \(O_{d,k}(Q^{-1/2})\), proving
Theorem~\ref{thm:smooth}.

\section{The third return and the length Hessian}\label{sec:jets}

We turn to Theorem~\ref{thm:triangle}. At a periodic triangle the
positions satisfy three reflection equations. Two successive
positions parametrize the section, so a return agreeing with the
identity to high order makes all three equations hold to that order
on a graph. Eliminating the third position gives a curvature identity
at each vertex. This works even for an isolated periodic state.

In the rest of the triangle argument \(L\) denotes perimeter. Let the successive
vertices be \(A,B_0,C\), with \(B_0\) denoting the middle vertex
to distinguish it from the map. In subscripts we use \(B\) for that vertex. Write
\(x,y,z\) for the Euclidean unit directions of \(AB_0,B_0C,CA\), and
\(l_x,l_y,l_z>0\) for their Euclidean lengths. Put
\[
 p_v=\dd F(v),\qquad H_v=D^2F(v),\qquad
 j_A n_A=p_z-p_x,\quad j_B n_B=p_x-p_y,\quad j_C n_C=p_y-p_z
\]
where \(n_i\) are outward unit normals and \(j_i>0\). Distinct transverse first
hits give a noncollinear triangle. The length functional on triples of boundary
points is
\[
 S=F(B_0-A)+F(C-B_0)+F(A-C),\qquad L=S(A,B_0,C).
\]
The support-function law says that each chord points along the outward normal to
the dual unit body at its momentum. The tangential components of adjacent momenta
agree at every vertex, so the first derivatives of \(S\) vanish at the orbit. Write
\(T_i\) for isometric inclusions of tangent spaces. At a stationary triple its
Hessian blocks include
\begin{equation}\label{eq:hessian}
\begin{split}
 S_{AA}&=T_A^*(H_x/l_x+H_z/l_z)T_A-j_A \II_A,\\
 S_{AB}&=-T_A^*H_xT_B/l_x .
 \end{split}
\end{equation}
The other blocks follow by cyclic permutation or transpose. The radial kernel of
\(H_x\) and transversality at both ends make \(S_{AB}\) invertible. Indeed \(H_x
T_B\) maps onto \(x^\perp\), and \(T_A^*\) is injective there. This applies to
every mixed block.

\paragraph{From the return to the stationary equations.} Say that a function
vanishes through order \(s\) when its value and all derivatives through order \(s\)
vanish at the base point. Assume \(B^3-\id\) vanishes through order \(s\ge1\). Use
the first two impacts as local coordinates, possible by the smooth first-hit law
and its inverse, the outgoing chord. The third point \(C\) is obtained from \(S_B=0\),
using invertibility of \(S_{BC}\). On this graph \(S_A,S_C\) vanish through order
\(s\). Indeed the next two impacts agree with the first two through order \(s\),
and the actual reflection equations at the third and fourth impacts hold
identically. Consequently \(S\) on the graph is constant through order \(s+1\).

Differentiating the graph identities gives a kernel of dimension \(2(d-1)\) for
\(D^2S\) through order \(s-1\), in the sense that multiplication by the graph
tangent matrix gives zero to this order. The mixed blocks force the kernel at the
center to have dimension at
most \(2(d-1)\), so equality holds. The projection of that kernel onto any two
vertex factors is invertible at the orbit, since both partial derivatives of the
third vertex map are invertible by the mixed blocks. Eliminating one variable
gives, through order \(s-1\),
\begin{equation}\label{eq:schur}
S_{AA}=S_{AC}S_{BC}^{-1}S_{BA}.
\end{equation}
For example, set the \(B\) variation to zero and solve the \(B\) row for the \(C\)
variation. The same argument works after cyclic permutation. In \eqref{eq:hessian}
the actual jump can be used to compute \(j_i,n_i\) to the required order since the
tangential reflection residuals vanish through order \(s\). This also follows in a
fixed boundary chart by separating the normal and tangent components of its second
derivatives.

\paragraph{Nullity.}
If at every triangular state a derivative through a fixed finite order is
nonzero, the asserted hypersurface cover follows. At any such state some component
derivative of \(B^3-\id\) of one lower order than its first nonvanishing derivative
has value zero and nonzero gradient. The regular parts of these scalar zero sets in
countably many charts give the cover. The collision density is smooth in these
charts.

\section{The planar curvature identity}\label{sec:planar}

In the plane the mixed blocks are scalars. We single out the
largest turn, where the curvature identity has a particularly
simple Euclidean limit. The two other identities will bound the
motion of the shortest side.

Use a counterclockwise triangle, reversing orientation of the coordinate frame if
needed. Denote directions also by their lifted angles. Take the turns at the
vertices to be
\[
 2a,\quad \pi-2b,\quad \pi-2c,\qquad a=b+c,
 \qquad z=x-2a,\quad y=x+\pi-2b .
\]
By cyclic relabeling and if needed time reversal take the smallest turn at \(A\)
and the largest at \(B_0\). Reversibility and conjugacy of the forward and backward
maps preserve the jet assumption. Then \(0<a\le\pi/3,\ 0<b\le c\), and the sine
rule gives
\[
 D_A=\sin 2a,\quad D_B=\sin 2b,\quad D_C=\sin 2c,\qquad
 (l_x,l_y,l_z)=\lambda(D_C,D_A,D_B).
\]
Let \(e_\theta=(\cos\theta,\sin\theta)\), \(J\) be the positive quarter turn,
\(h(\theta)=F(e_\theta)\), \(r=h+h''>0\). Thus
\(p_\theta=h e_\theta+h'Je_\theta,\ p'_\theta=r Je_\theta\), and
\(H_\theta=r(Je_\theta)(Je_\theta)^*\). Write
\[
 H=h_x D_C+h_y D_A+h_z D_B,\qquad L=\lambda H.
\]
For each vertex let \(u_i\) be minus the outgoing unit direction dotted with
\(n_i\), and \(v_i\) the incoming unit direction dotted with \(n_i\). Both are
positive. Write \(E_i=u_i/v_i\). In the tangential coordinates \(Jn_i\), the mixed
entries in \eqref{eq:hessian} are positive, for instance \(S_{AB}=r_x u_A
v_B/l_x\).

Denote the unsigned table curvature at contact \(i\) by
\(\kappa_i\). At a state with \(\dd B^3=I\), \eqref{eq:hessian}--\eqref{eq:schur} imply
\begin{equation}\label{eq:kb}
 K_B:=\frac{H}{j_B}\bigg[
 \frac{r_x v_B^2}{D_C}+\frac{r_y u_B^2}{D_A}
 -\frac{r_xr_y}{r_z}u_Bv_B\frac{E_A}{E_C}
                  \frac{D_B}{D_C D_A}\bigg]=L\kappa_B.
\end{equation}
The last term comes from
\(S_{BA}S_{AC}^{-1}S_{CB}\) in the scalar elimination at \(B_0\),
after multiplication by \(L/j_B\). The analogous formulas hold at
\(A,C\). For \(s=2\) or \(3\), keep \(B_0\) fixed and vary
the incoming ray. Reflection determines \(y\), and the two other hits determine
\(z\). The derivatives of \(K_B\) along this path of orders \(1\)
through \(s-1\) vanish at the orbit by \eqref{eq:schur} and constancy
of \(L\) to the required order. All
directions in \eqref{eq:kb} are those of the actual triangle, with normals computed
from the momentum jumps. In particular no assumption about the curvature at a
neighboring nonperiodic state enters these derivatives.

\subsection{Control of the closing direction for short sides}\label{sec:slopes}

Primes on angles below refer to differentiation along the fixed-\(B_0\) path in the
coordinate \(b\). Differentiating the tangential reflection law at \(B_0\) gives
\[
 \omega=\frac{r_x v_B}{r_y u_B},\qquad
 x'=\frac{2}{1+\omega},\qquad y'=-\omega x'.
\]
The speeds of \(A,C\) along their respective tangents \(Jn_A,Jn_C\) are \(l_x
x'/u_A,l_y y'/v_C\). Projection of the differentiated chord \(CA\) gives
\begin{equation}\label{eq:zprime}
z'=x'\frac{P-Q}{D_B},\qquad
 P=D_C/E_A,\quad Q=\omega E_C D_A.
\end{equation}
This formula holds through first derivative at the base point under the jet
assumption, since the true normals at \(A,C\) equal the jump normals through that
order.

Simply estimating the numerator of \eqref{eq:zprime} by a constant would lose a
factor \(1/b\). Instead use \(K_A,K_C\ge0\) from \eqref{eq:kb} and its cyclic
versions. Multiplying out their positive factors gives
\begin{equation}\label{eq:slope}
-\frac{r_x}{r_z}E_A D_B \ \le\ P-Q\ \le\      \omega\frac{r_y}{r_z E_C}D_B.
\end{equation}
For example, multiplying \(K_A\) by \(D_BD_Cj_A/H\) gives
\[
 r_xu_A^2D_B+r_zv_A^2D_C-
 \frac{r_xr_z}{r_y}u_Av_A\frac{E_C}{E_B}D_A .
\]
Division by \(r_zu_Av_A\) gives the left inequality. At \(C\)
multiply \(K_C\) by \(D_AD_Bj_C/H\) and divide by \(r_z u_Cv_C/\omega\)
to obtain the right one.

\section{Uniform exclusion of third-order agreement in the plane}\label{sec:grazing}

Suppose there are examples with third-order agreement and \(h\to1\) in \(C^4\). The
tables may change along this sequence. All constants below are uniform along the
sequence.

\subsection{Normalization at the fixed contact}\label{sec:normalize}

Make a linear change of coordinates, tending to an orthogonal change, so that
\(n_B=e_0,\ h(0)=r(0)=1,\ h'(0)=0\). To see this explicitly, choose the unit
direction \(v\) for which \(p_v\) is a positive multiple of the original \(n_B\).
In old coordinates take the first column of the new basis to be \(v/F(v)\), and the
second the positively oriented tangent rescaled so that \(D^2 F(v/F(v))\) on this
column has value one. The norm in this basis has the stated data. This
transformation conjugates the billiards by the length law and preserves the
curvature signs. It preserves \(C^4\) convergence to the circle. Angular gaps
between directions, including gaps to an antipode, change by factors \(1+o(1)\) by
the derivative of the induced angular diffeomorphism. Hence we can work in a range
with fixed compact closure
\[
 0<a\le a_*<\pi/2,\qquad 0<t=b/a\le t_*<1,\qquad
 a\le\pi/3+o(1),\quad t\le1/2+o(1).
\]
The symbols for lengths, angles and curvatures now refer to this new Euclidean frame.

Put \(y_0=y-\pi=x-2b\). Reversibility gives \(p_y=-p_{y_0}\). The fixed normal at \(B_0\) means
\[
 (p_x+p_{y_0})\cdot Je_0=0 .
\]
The relevant branch has \(x=x(b)\to b\) in \(C^3\) on the range in use. Indeed at
the circle the derivative with respect to \(x\) is \(2\cos b>0\), and the positive
jump selects this branch. Also \(x(0)=0,\ x'(0)=1\). Here and below one can take
\(a_*=11/10,\ t_*=11/20\) for large indices.

All quantities \(E_i,\omega\) extend smoothly as functions of \(a,b\) down to zero with
uniformly bounded derivatives through order two. At \(A\) use the exact quotient
\begin{equation}\label{eq:ea}
E_A=\frac{\int_z^x r(w)\sin(x-w)\,dw}
           {\int_z^x r(w)\sin(w-z)\,dw}.
\end{equation}
After \(w=z+2a s\), cancel \((2a)^2\), using \(\operatorname{sinc} u=\sin(u)/u\)
with value one at zero. The denominator stays positive. At \(B_0,C\) the
unnormalized jump projections have denominators bounded away from zero since
\(b,c\) stay below \(\pi/2\). All ratios tend to one in \(C^2\). In \eqref{eq:ea}
only \(C^2\) convergence of \(r\) is needed.

It follows from \eqref{eq:zprime}--\eqref{eq:slope} that \(|z'|+|a'|\) is bounded
uniformly. Differentiating \eqref{eq:zprime}, the numerator derivative is bounded,
while \(P-Q=O(D_B)\) at the base point. Hence
\begin{equation}\label{eq:abound}
|a'|\le C,\qquad b|a''|\le C.
\end{equation}
These are pointwise bounds where the return jets vanish. They do not require
estimates on a whole interval of periodic rays.

\subsection{Removing the short-side denominators}\label{sec:expand}

Let \(\eta=r'(0)\). With \(\varepsilon=\|h-1\|_{C^4}\) in the normalized frame, write \eqref{eq:kb} as
\begin{equation}\label{eq:expand}
K_B(a,t)=2\cos^3 b+\eta b f(t)+R(a,t),\qquad
 f(t)=\frac{2t-4/3}{1-t},\qquad b=a t .
\end{equation}
The uniform bounds required for the remainder are
\begin{equation}\label{eq:remain}
\begin{array}{lll}
 |R_a|\le C\varepsilon a t,& |R_t|\le C\varepsilon a^2,&
 |R_{aa}|\le C\varepsilon,\\
 |R_{at}|\le C\varepsilon a,& |R_{tt}|\le C\varepsilon a^2.&
 \end{array}
\end{equation}
Here subscripts \(a,t\) denote partial derivatives of the two-variable remainder.

For the circle all ratios in \eqref{eq:kb} are one, \(u_B=v_B=\cos b\), \(j_B=2\cos
b\). The identities \(D_A+D_B+D_C=4\sin a\cos b\cos c\) and \(D_A+D_C-D_B=4\cos
a\cos b\sin c\) give \(K_B=2\cos^3 b\). Its derivative along the
fixed-\(B_0\) path is \(-6\cos^2 b\sin b\ne0\) for \(0<b\le\pi/6\).
Thus \eqref{eq:schur} rules out agreement through order two in the
Euclidean plane. For any normalized norm \(K_B(a,0)=2\), by direct
substitution in \eqref{eq:kb} for \(a>0\).

For clarity, factor \(2a\) from every \(D\) in \eqref{eq:kb}, including those in \(H\). Use
\[
 d_A=\operatorname{sinc}(2a),\quad d_B=t\operatorname{sinc}(2b),
 \quad d_C=(1-t)\operatorname{sinc}(2(a-b)).
\]
Treat \(a,b,t\) temporarily as independent, leaving \(x=x(b),\,z=x-2a\). The
resulting expression \(\mathcal K(a,b,t)\) restricts to \(K_B(a,t)\) at \(b=at\).
It has no small denominators. By \eqref{eq:ea}, the implicit normal
equation and the displayed \(d_i\), we have
\[
 \partial_{(a,b)}^\alpha\partial_t^j
   (\mathcal K-\mathcal K_{\rm circle})=O(\varepsilon),
 \qquad |\alpha|\le2,\quad 0\le j\le2 .
\]
Here \(|\alpha|\) is the total order in \((a,b)\). Independently,
the \(j\) explicit \(t\) derivatives act only on the rational weights,
so at most two derivatives of \(r=h+h''\) occur. The estimates hold
also along \((sa,sb,t)\), \(0\le s\le1\).

To compute the linear term after restriction, use
\[
 \begin{split}
 x&=b+O(a^2),\quad y_0=-b+O(a^2),\quad z=b-2a+O(a^2),\\
 r_x&=1+\eta b+O(a^2),\quad r_y=1-\eta b+O(a^2),\quad
 r_z=1+\eta(b-2a)+O(a^2),\\
 E_A&=1-2\eta a/3+O(a^2),\qquad E_C=1+O(a^2).
 \end{split}
\]
The \(E_A\) coefficient follows by integrating the first-order weights \(1-s,s\) in
\eqref{eq:ea}. Also \(u_B,v_B=1+O(a^2),\ j_B=2+O(a^2)\), and all three \(h\)'s are
\(1+O(a^2)\). Thus the constant and linear terms of \eqref{eq:kb} are those of
\[
 \frac{r_x+(1-t)r_y-t(r_xr_y/r_z) E_A}{1-t},
\]
giving exactly \eqref{eq:expand}. To verify \eqref{eq:remain}, subtract the
constant and the terms linear in \(a,b\) from \(\mathcal K-\mathcal K_{\rm
circle}\) before restriction. The resulting function and its first \(a,b\)
derivatives are \(O(\varepsilon a^2)\) and \(O(\varepsilon a)\) on \(b=at\),
respectively, also after either one or two explicit \(t\) derivatives, by Taylor's
formula. Differentiating the restriction uses \(\partial_a+t\partial_b\) and
\(\partial_t+a\partial_b\). This proves all the stated bounds except for the extra
factor \(t\) in \(R_a\), which follows from \(R_a(a,0)=0\) and the bound for
\(R_{at}\).

\subsection{The two derivative conditions are incompatible}\label{sec:contradiction}

Along the fixed-\(B_0\) path set \(W=1-t a'\). Then \(t'=W/a\) and
\(t''=-2a'W/a^2-t a''/a\). Equations \eqref{eq:abound} and \eqref{eq:remain} give
\(R'=O(\varepsilon a),\ R''=O(\varepsilon)\), including the term \(R_a a''\).
Differentiating \eqref{eq:expand} yields the two necessary equations
\begin{equation}\label{eq:two}
\begin{split}
 0&=-6\cos^2 b\sin b+\eta[f+t W f']+O(\varepsilon a),\\
 0&=12\cos b\sin^2 b-6\cos^3 b+
       \frac{\eta}{a}\left[W^2(2f'+t f'')-a t^2 a''f'\right]
       +O(\varepsilon).
\end{split}
\end{equation}
Here \(f',f''\) are ordinary derivatives with respect to \(t\).

Take a converging subsequence of \(a,t\). If \(a\) stays away from zero, the
bracket in the second line is bounded by \eqref{eq:abound}, and \(\eta\to0\). The
first equation then forces \(b\to0\), contradicting the second. Suppose
\(a\to0,\ t\to\tau\in[0,1/2]\). We claim
\[
 W\longrightarrow1-\tau,\qquad a t^2 a''\longrightarrow0.
\]
At \(\tau=0\) this follows from \eqref{eq:abound}. For \(\tau>0\),
\eqref{eq:zprime} written using \(d_A,d_B,d_C\) makes \(a'=(x'-z')/2\) a smooth
function of \(a,t\) with bounded first derivatives, converging in \(C^1\) there to
the circle formula. At \(a=0\) that limiting formula gives
\(z'=((1-t)-1)/t=-1,\ a'=1\) identically in \(t\). Thus \(a'\to1\) and the
partial derivative of the
formula for \(a'\) in \(t\) tends to zero. The chain rule using \(a t'=W\) gives
\(a a''\to0\). This argument differentiates \eqref{eq:zprime} just once.

The limiting bracket in the second line of \eqref{eq:two} is
\[
 (1-\tau)^2(2 f'(\tau)+\tau f''(\tau))=\frac{4}{3(1-\tau)}>0 .
\]
Hence \(\eta/a\to9(1-\tau)/2\). Dividing the first line by \(a\) now gives
\[
 0=-6\tau+\frac{9(1-\tau)}2
       \frac{8\tau-4}{3(1-\tau)}=-6(1-\tau),
\]
which is impossible. This proves the planar assertion even for triangles with an
arbitrarily short side and an arbitrarily small turn simultaneously.

\section{Tilting the triangle in higher dimensions}\label{sec:tilt}

We prove the remaining order bound in Theorem~\ref{thm:triangle}. Rotating the
plane of the triangle supplies an additional derivative test. It suffices that
\(F\) tend to Euclidean in \(C^3\). Suppose a sequence had agreement of the third
return through order two. Work at the vertex \(A\) of smallest turn \(2a\), so
\(0<a\le\pi/3\). In its triangle plane put
\[
 n=\frac{z-x}{|z-x|},\qquad \tau=\frac{x+z}{|x+z|},\qquad
 x=\cos a\,\tau-\sin a\, n,\quad z=\cos a\,\tau+\sin a\,n.
\]
In this section \(x,y,z\) are unit vectors. Set \(R=l_z/l_y,\ U=l_x/l_y\). The
smallest exterior turn corresponds to the largest interior angle. Thus \(l_y\) is
the longest side and \(R,U\le1\). Write \(N\) for the orthogonal complement of the
plane. Each of the other two turns is at least \(\max(2a,\pi-2a)\ge\pi/2\), by
minimality and the sum of the turns. Consequently \(x-y,y-z\) have lengths
uniformly bounded below and the Euclidean jump normals at \(B_0,C\) have
projections on \(y\) bounded away from zero in magnitude.

Choose a unit \(\nu\in N\). Let \(D\) be the skew map \(D\tau=\nu,\ D\nu=-\tau\),
zero on the orthogonal complement of their span. Keep \(A\) fixed and vary \(x\)
with \(\dot x=Dx\), using the inverse reflection at \(A\) to determine \(z\). This
is a path on the triangle graph of Section~\ref{sec:jets} after cyclic relabeling.
A dot denotes its derivative at the orbit. As \(F\to|\cdot|\) we have uniformly
\begin{equation}\label{eq:rot}
n_A=n+o(1),\qquad \dot z=Dz+o(1).
\end{equation}
The first estimate follows by integrating the derivative of \(p_v-v\) on the
shorter unit-sphere arc. Its length is at most \((\pi/2)|z-x|\). For the second,
away from grazing use ordinary transverse intersection. At grazing write the dual
unit surface locally as \(g(p)=0\), where \(g\) tends in \(C^2\) to
\((|p|^2-1)/2\). Such defining functions follow by radial projection of \(v\mapsto
p_v\), a \(C^2\) perturbation of the sphere parametrization. Solve for the other
intersection \(p_x+\sigma n_A\) using the divided equation
\[
 \int_0^1 \nabla g(p_x+u\sigma n_A)\cdot n_A\,du=0 .
\]
Its derivative in \(\sigma\) tends to \(1/2\) near grazing. It therefore gives the
\(C^1\) limit even at a double intersection. The normal direction of this second
momentum is \(z\). The limiting reflection at fixed normal \(n\) takes \(\dot
x=\cos a\,\nu\) to \(\cos a\,\nu=Dz\). This proves \eqref{eq:rot}, including
sequences with \(a\to0\).

Since \(A\) is fixed, differentiating the hits \(A+l_x x,\ A-l_z z\) gives
\[
 \dot l_x/l_x=-n_B\cdot\dot x/(n_B\cdot x)=o(1),\qquad
 \dot l_z/l_z=-n_C\cdot\dot z/(n_C\cdot z)=o(1).
\]
The two normals are \(o(1)\) from their Euclidean values in the plane and the
denominators stay separated from zero. Differentiate \(l_x x+l_y y+l_z z=0\), using
\(R,U\le1\). This gives
\[
 \dot l_y/l_y=o(1),\qquad \dot y=Dy+o(1),\qquad
 \dot R,\dot U=o(1).
\]
Through first order the normals at \(B_0,C\) are the normalized jumps. They and
their derivatives therefore agree up to \(o(1)\) with the Euclidean normals and
their rotations by \(D\). This assertion uses no bounds on the table's derivatives.

Elimination \eqref{eq:schur} now gives, in the fixed tangent plane \(T_A\), through order one,
\begin{equation}\label{eq:higher}
\frac{j_A l_x l_z}{l_y}\,\II_A =
 K:= T_A^*\left[R H_x+U H_z+
 H_z T_C(T_B^* H_y T_C)^{-1}T_B^*H_x\right]T_A.
\end{equation}
The inverse here is uniformly bounded. In Euclidean adapted frames it is the
inverse of the identity on \(N\) and of a scalar of magnitude at least \(1/2\) on
the remaining line. The perturbation is \(o(1)\). The expression is independent of
tangent bases, which can be chosen in smooth local charts of the normals with
bounded first derivatives by compactness.

Identify \(n_A^\perp\) with \(n^\perp\) by a fixed rotation \(I+o(1)\) at each
orbit. The terms in \eqref{eq:higher} and their first derivatives then give
\[
 K=K_0+o(1),\qquad \dot K=[D,K_0]+o(1),
\]
where \(K_0\) is the Euclidean right side, evaluated at the same directions and
ratios. Indeed \(H_v\) and its first derivative differ by \(o(1)\) from \(I-vv^*\)
and its derivative, and all the limiting data vary by the single rotation fixing
\(n\). The two Euclidean eigenvalues on \(\R\tau\) and \(N\) are
\[
 k_\parallel=\sin^2 a\,(R+U-1),\qquad k_\perp=R+U+1 .
\]
For the first, the planar factors of the mixed product in \eqref{eq:higher} give
\(-\sin^2 a\) after cancellation of the two opposite-end normal projections. On
\(N\) each factor is the identity. Since \(R+U\ge1\), the gap is at least two.

By the left side of \eqref{eq:higher}, \(\dot K\) must be a scalar multiple of
\(K\). Yet in the \(\tau,\nu\) entries the determinant
\[
 K_{\nu\nu}\dot K_{\nu\tau}-K_{\nu\tau}\dot K_{\nu\nu}
   = k_\perp(k_\parallel-k_\perp)+o(1)
\]
has magnitude bounded away from zero. This proves the higher-dimensional assertion
and, by Section~\ref{sec:jets}, the hypersurface cover in both cases.

\section{Sharpness and position--momentum duality}\label{sec:sharp}

\subsection{First-order agreement in every dimension}\label{sec:equilateral}

At the three radial normals of an equilateral triangle inscribed in a unit circle,
prescribe the vertices themselves as support points. With the Euclidean norm take
\(\II\) equal to \(1/4\) along each in-plane tangent and to the identity on \(N\),
with no cross terms. All curvatures are positive. At every vertex \(j_i=\sqrt3\),
all lengths are \(\sqrt3\), and the in-plane projection magnitudes are
\(\sqrt3/2\). Formula \eqref{eq:hessian} gives the scalar matrix with all entries
\(\sqrt3/4\) in the plane and, for each independent direction in \(N\), the matrix
with all entries \(-1/\sqrt3\). Each has rank one. Thus the cyclic Hessian kernel
has dimension \(2(d-1)\), with arbitrary variations at the first two vertices
determining the third. The linearized reflection equations are precisely these
Hessian rows. Uniqueness of the next linearized hit by the invertible mixed blocks
implies \(dB^3=I\).

For a global realization use the support \(1+\frac32(\tau_i\cdot n)^2\) near each
radial normal \(n_i\) on the unit sphere, where \(\tau_i\) is the corresponding
in-plane unit tangent. Its spherical support matrix at the center is
\(I+3\tau_i\tau_i^*\), with inverse the required \(\II\). Use the logarithmic
cutoff of Section~\ref{sec:dualbody} in three
disjoint caps, here without antipodal copies. The deviation and its
gradient vanish to orders two and one at the center of each cap.
The same support matrix estimate gives a smooth table with
\(\II>0\) everywhere. Its chords are transverse first hits.

The Euclidean upper bounds of Sections~\ref{sec:expand} and~\ref{sec:tilt}
now give order exactly two in every dimension. This is sharp even
among nearby norms in higher dimensions. The next example attains
order three in the plane.

\subsection{Optimal third order in the plane}\label{sec:optimal}

There are norms converging smoothly to the Euclidean norm and everywhere positively
curved tables on which the third return at a triangle agrees with the identity
through second order. We prove the assertion because a test using only the first
derivative of \eqref{eq:kb} could otherwise look sufficient.

Take \(0<b\ll1,\ s=\sin b,\ k=\cos b\), and use the positions and directions
\[
 B_0=(0,0),\quad A=(-k,-s),\quad C=(-k,s),\qquad
 x=b,\quad y=\pi-b,\quad z=-\pi/2 .
\]
Then \(a=\pi/4+b/2,\ c=\pi/4-b/2,\ D_A=D_C=k,\ D_B=2sk\). Use points of the unit
circle as momenta at all three directions. Keep circular neighborhoods at \(x,y\),
and at \(z\) prescribe
\[
             r_z=\rho=s+\frac{1-s^2}{1-2s}.
\]
This is realized by adding \((\rho-1)\theta^2\chi_0(\theta)/2\) to the dual support
in the angular coordinate \(\theta\) centered at \(z\), and copying at its
antipode. Take a fixed smooth cutoff supported in \(|\theta|<\pi/8\) and equal to
one near zero. The supports converge in \(C^\infty\) to one and have \(h+h''>0\)
for small \(b\). They give the required reversible strongly convex norms.

Prescribe the table normals by the jumps. At each vertex both other vertices lie
strictly on the inner side since the reference directions and momenta coincide. By
\eqref{eq:kb} and its cyclic versions the desired curvatures are
\[
 L=2(1+s),\qquad
 L\kappa_A=L\kappa_C=2\sin^3 a,\qquad
 L\kappa_B=2k(1+s)(1-s/\rho)>0.
\]
Indeed the terms proportional to \(\rho/D_B\) cancel at \(A,C\) since \(D_A=D_C\).
These three conditions give a rank-one Hessian \(M=S''\) with positive mixed
entries, since each diagonal is the product of its two adjacent mixed entries
divided by the opposite one. Its kernel \(V\) is the tangent plane of the graph
\(S_B=0\). The other two reflection residuals vanish to first order on this graph.

Keep \(B_0\) fixed as in Section~\ref{sec:planar}. Now \(x'=1,\ y'=-1,\ z'=0\) at
the orbit by \eqref{eq:zprime}. For the first derivative of \eqref{eq:kb} we may
therefore differentiate along the displayed symmetric angles, holding \(\rho\)
fixed. The derivative of \(2\sqrt{1-s^2}(1+s)(1-s/\rho)\) vanishes exactly when
\[
                      (1-2s)(\rho-s)=1-s^2.
\]
This holds by construction.

Here is why that single cancellation suffices after choosing the third derivatives
of the three local table graphs. Use tangent coordinates in the three vertex
factors with coordinate vectors \(e_A,e_B,e_C\), and let \(T=S'''\) at the orbit.
Write \(w\) for the nonzero tangent to the fixed-\(B_0\) path. Differentiating
\(M_{BB}-M_{BA}M_{CB}/M_{CA}\) along that path gives
\[
 T(w,u,v)=0,\qquad
 u=e_B-\frac{M_{BA}}{M_{CA}}e_C,\qquad
 v=e_B-\frac{M_{CB}}{M_{CA}}e_A.
\]
Indeed the Schur difference equals \(j_B(K_B/L-\kappa_B)\) through order one on
that path by \eqref{eq:hessian} and the first-order reflection residuals, and
\(L'=0\). The three vectors \(w,u,v\) belong to \(V\), and their lines are the
three distinct kernels of the coordinate restrictions \(ds_B,ds_A,ds_C\) there.
Evaluation on this triple is a nonzero linear functional on the four-dimensional
space of symmetric cubics on \(V\). It annihilates the three pure cubes of the
coordinate restrictions. These are independent, since any two restrictions give
coordinates and the third is a linear combination with both coefficients nonzero.
Hence \(T|_V\) is a sum of precisely such pure terms, allowing zero coefficients.

Changing the normal third derivative of a local table parametrization by \(d_i\)
adds \(j_i d_i\,ds_i^3\) to \(T\), with no effect on lower jets. Choose the three
\(d_i\) to make \(T|_V=0\). On the graph \(S_B=0\) the second derivative of the
gradient then takes values in \(V^\perp\). Indeed its two terms are \(T\)
contracted with two graph tangents and \(M\) applied to the second derivative of
the graph parametrization. Its \(B\) component is identically zero, and \(V^\perp\)
is a line with nonzero \(B\) component. Thus the full gradient vanishes through
order two on this graph. By invertibility of the mixed blocks, the next hit
obtained by solving at \(C\) agrees through order two with \(A\), and the following
hit obtained there agrees through order two with \(B_0\). This is the second-order
return claim. Theorem~\ref{thm:triangle} forces a nonzero third derivative for
sufficiently small \(b\).

\subsection{Completion with positive curvature}\label{sec:positive}

For these planar data take a local graph in tangent and inward coordinates
\((u,v)\) with \(v=g_i(u)\), using the prescribed quadratic and cubic terms. It has
\(g_i''>0\) on a small interval. Extend \(g_i''\) by a smooth convex combination
with a small positive integrable tail, for instance \(\delta e^{-u^2}\), and
integrate twice from zero. By shrinking the interval and \(\delta\), the slope is
uniformly as small as desired while retaining the local graph. All strict support
inequalities at the other sites persist. The mean of the three vertices is on the
strict inner side of every extended graph for small choices.

Use the constraints \(e^{g_i(u)-v}-1\le0\) and a large enclosing ball constraint
\(|X|^2-R_0^2\le0\). The first has Hessian
\[
                e^{g_i-v}\big[g_i''\,du^2+(g_i'\,du-dv)^2\big]>0 .
\]
Smooth their maximum using successive \((a+b+\psi_\delta(a-b))/2\), with
\(\psi_\delta\) the convolution of absolute value with an even smooth probability
density supported in \((-\delta,\delta)\). Each Hessian is a convex combination of
positive definite Hessians plus a nonnegative form. The smoothing agrees with the
larger input at separation \(\ge\delta\) and has error at most \(\delta/2\). Small
choices preserve the active constraints near the three contacts and the negative
value at the interior point. The zero level is regular by convexity, hence the
bounded negative sublevel has \(\II>0\) everywhere. This realizes the required
jets, and strict convexity ensures the first-hit property.

\subsection{Interchanging position and momentum}\label{sec:duality}

\begin{proof}[Proof of Corollary~\ref{cor:dual}]
We use the duality of Minkowski billiards \cite[Theorem~7.1]{GT}.
Suppose the table has positive second fundamental form everywhere and is centrally
symmetric about zero after translation. Let \(L_F\) denote the dual unit body of
the norm. Use \(\operatorname{int} L_F\) as the new table and
\(G=h_{\overline\Omega}\), the support function of the old table, as the new norm.
The curvature and symmetry hypotheses give a smooth reversible strongly convex norm
by the support-matrix argument. For an old orbit with contacts \(X_i\) and outgoing
momenta \(p_i\), the new contacts and outgoing momenta are
\[
                          (p_i,-X_{i+1}).
\]
Indeed \(p_{i+1}-p_i\) is a positive multiple of the outer normal of
\(\overline\Omega\) at \(-X_{i+1}\), and the new jump \(-X_i+X_{i+1}\) is normal to
\(L_F\) at \(p_i\) in the outward sense. The strict signs follow from the old
transverse chords, and strict convexity gives first hits. This state change is a
smooth local conjugacy, with inverse obtained by following the old line of
direction normal to \(L_F\) at \(p_i\) backwards from \(X_{i+1}\) to \(X_i\). This
proves the dual assertion when the old table support is sufficiently close to the
sphere in the stated topology, up to an invertible linear map.
\end{proof}

\subsection{How many derivatives of the norm are needed?}\label{sec:threshold}

\begin{proposition}\label{prop:threshold}
Let \((k,r)\) be as in Theorem~\ref{thm:triangle}. For every
\(0<\alpha<1\) there are smooth norms arbitrarily close to Euclidean
in \(C^{k-1,\alpha}\) and smooth tables with \(\II>0\) everywhere
having a triangular orbit of order greater than \(r\). In the plane
one can obtain order at least five.
\end{proposition}

We record the jet calculation used here and in the next section.
On the six independent contact patches use the action
\[
 \mathcal S=\sum_{i=0}^2 p_i\cdot(X_{i+1}-X_i).
\]
At a stationary configuration its momentum Hessian block is negative
definite, by curvature and positive lengths. Eliminating the momenta
by stationarity gives the length function \(S\). Consequently the
Hessian kernel of \(\mathcal S\) projects isomorphically onto that
of \(S\): the momentum variations are the derivatives of the chord
momenta. Suppose this kernel has dimension \(2(d-1)\). Use the first
two positions as free variables and solve the other four stationary
rows (one position and three momenta). The corresponding principal
block is invertible: its coordinate space complements the kernel by
the mixed blocks in \eqref{eq:hessian}, and the form on the quotient
by its kernel is nondegenerate.

Write \(\mathcal S_{\rm red}\) for the resulting function. For
\(s\ge1\), agreement of the return through order \(s\) is equivalent
to constancy of \(\mathcal S_{\rm red}\) through order \(s+1\).
Indeed its gradient is the two remaining reflection residuals.
The solved position row enforces reflection at the third vertex;
the other two, in cyclic order, determine the two subsequent hits
to the same order by mixed invertibility. Conversely the actual
third hit gives a triple satisfying all three equations through
order \(s\) under the return assumption, so it agrees with the
implicit solution to that order.

Use graph coordinates \(\xi_j\) for the six patches \(\Gamma_j\),
and let \(g_j\) denote the dependent scalar coordinate. Let \(c_j\)
be the corresponding component of the ambient gradient of
\(\mathcal S\), nonzero because the ambient gradient is a nonzero
normal. Write \(\omega_j=d\xi_j\) on the kernel. At order \(n\ge3\)
the entire dependence of \(D^n\mathcal S_{\rm red}\) on the
\(n\)-th graph derivatives is
\begin{equation}\label{eq:highest}
 \sum_j c_j D^n g_j[\omega_j,\ldots,\omega_j].
\end{equation}
Indeed derivatives of the parametrization of order \(n\) pair with
the zero gradient and those of order \(n-1\) pair in the Hessian
with a kernel vector. Computing the remaining derivatives through
order \(n-2\) by implicit differentiation uses graph jets only
through order \(n-1\). The lower terms are rational in those jets.
In the plane, if the six forms have \(h\) distinct lines, the rank
in \eqref{eq:highest} is \(\min(h,n+1)\): in a basis avoiding poles,
row and column scalings give a Vandermonde matrix.

\begin{proof}[Proof of Proposition~\ref{prop:threshold}]
First consider the planar example of Section~\ref{sec:optimal}.
Write \(x_i\) for the three scalar tangent variations of position,
in cyclic order. The rank-one length Hessian has positive mixed
entries \(m_i=S_{i,i+1}\). Its kernel has equation
\(\sum w_i x_i=0\), with \(w_i>0\) and
\(w_i/w_{i+1}=m_{i+2}/m_{i+1}\). The momentum variation on edge
\(i\) is, up to nonzero scaling,
\[
 u_i x_i+v_{i+1}x_{i+1},
\]
by differentiating the chord angle, with the positive projections
of Section~\ref{sec:planar}. It is proportional to the opposite
position form just when \(u_i/v_{i+1}=m_{i+2}/m_{i+1}\).
At least one momentum line is not a position line: for edge
\(AB_0\) the equality would require \(\rho=2s\), whereas
\(\rho\to1\). Thus the cubic rank is four.

Perturb the three radii of the dual arcs arbitrarily little, fixing
centers and tangents. This varies the three positive \(m_i\)
independently, so all three displayed ratio equalities can be
avoided. Reset the table curvatures by \eqref{eq:schur} to keep
rank one; they stay positive. The three momentum lines are distinct
from one another since any two consecutive momenta determine a state
locally by the table Gauss map and the linearized reflection law.
We therefore have six distinct lines. For each fixed small \(b\),
restore the vanishing cubic by arbitrarily small changes of third
jets, using a four-column minor already invertible before the
perturbation. Now solve successively for fourth and fifth jets to
annul the quartic and quintic by \eqref{eq:highest}. This gives
agreement through order four. The last two adjustments need not be
small.

For \(d\ge3\) start instead with Section~\ref{sec:equilateral}.
Keep the unit momenta at the three unit directions and change
\(D^2 F\) there only on the in-plane transverse line, from one to
\(r_i>0\) on edge \(i\). In the plane reset the table curvatures to
keep rank one as before. On the common normal space \(N\) change
nothing. For \(r_i\) sufficiently close to one all curvatures are
positive. The Hessian kernel, with in-plane and normal position
variations \(x_i\in\R\) and \(y_i\in N\), is given by
\[
 \sum a_i x_i=0,\qquad \sum y_i=0,\qquad a_i=1/r_{i+1},
\]
since the mixed plane entries are proportional to \(r_i\).
The two components of the momentum variation on edge \(i\) are
nonzero multiples of \(x_i+x_{i+1}\) and \(y_{i+1}-y_i\), respectively.
Take jets invariant under orthogonal transformations of \(N\).
The reduced cubic is then a pure cubic in \(x\) plus terms linear
in \(x\) and quadratic in \(y\), the latter involving only scalar
products. The pure cubics are spanned by the cubes of the six
plane forms for pairwise distinct \(a_i\).

For the mixed terms the available changes of third jets give
independent multiples of
\[
 x_i |y_i|^2,\qquad (x_{i+1}+x_{i+2})|y_{i+1}-y_{i+2}|^2
 \qquad (i\bmod 3).
\]
The three \(|y_i|^2\) form a basis for the invariant quadratic forms
on \(\sum y_i=0\), since they recover the three scalar products of
\(y_0,y_1\). Modulo the first three mixed terms, evaluate the
coefficient of \(|y_i|^2\) at \(x_i=0\), \(x_{i+1}=a_{i+2}\),
\(x_{i+2}=-a_{i+1}\). Using
\(|y_{i+1}-y_{i+2}|^2=2|y_{i+1}|^2+2|y_{i+2}|^2-|y_i|^2\),
row \(i\) of the remaining matrix, in column order \(i,i+1,i+2\), is
\[
 (a_{i+1}-a_{i+2},-2a_{i+1},2a_{i+2}).
\]
Its determinant is \(-6\) at \((1,2,3)\). Thus one can choose the
\(a_i\) arbitrarily close to one with full rank. All cubic terms can
then be canceled. This gives agreement through order two.

Finally these finite jets can be realized with the stated closeness.
At positive curvature the passage between graph and support jets
through any order \(n\ge2\) is smooth in both directions: the
first derivative of the support uses the inverse normal map only
through order \(n-1\) for the \(n\)-th derivative, and conversely
the graph slope is determined by the normal. Use disjoint normal
caps, copied at antipodes for the dual body. At each planar \(b\)
make the perturbations through order three so small on its fixed
caps that their \(C^{3,\alpha}\) cost is less than \(b\); in higher
dimensions make the quadratic changes on fixed caps. A homogeneous
term of degree \(j\ge k\) with a fixed cutoff rescaled to radius
\(\delta\) costs \(O(\delta^{j-k+1-\alpha})\) in
\(C^{k-1,\alpha}\), with the coefficient fixed before shrinking.
Thus even the large remaining jets cost arbitrarily little. Table
jets are realized by Section~\ref{sec:positive} in the plane and
by the support cutoff of Section~\ref{sec:equilateral} in higher
dimensions, adding the cubic terms on smaller caps. The unchanged
centers and tangents keep the original triangle transverse.
\end{proof}

\section{Planar triangles for arbitrary norms}\label{sec:generic}

We allow any smooth reversible strongly convex planar norm. Except
where specified, both the table boundary and the dual oval have
positive curvature everywhere.
Represent the arcs at the six contacts of a triangle by alternating
position and momentum graphs. Their six parameters depend on two
free coordinates.

For five complex analytic mirrors, Jandhyala
\cite[\S7.2, Lemma~7.1 and the ensuing discussion]{Jandhyala}
uses stationarity and the kernel of the cyclic Hessian to cancel the
two highest orbit derivatives. Vandermonde inversion on binary quartics recovers
the fourth derivatives of the mirrors, and two commuting rational
vector fields reconstruct the germs. We derive the equations below
directly from the signed action, independently of the classification
in that preprint.

Here the fifth powers of the six parameter differentials must span
the binary quintics to recover fifth derivatives from fourth jets.
At density points of the periodic set only opposite contacts can
give proportional differentials. We rule out a positive-area set of
such coincidences by working at a density point of that set. We then
recover convergent Taylor series at almost every periodic triangle.
For the generic order bound we cannot discard even one exceptional
orbit. We count jets separately according to the number of distinct
parameter lines. Finally, an invariant ideal gives an
effective test for compatibility of the two vector fields.

\begin{theorem}[Planar rigidity and generic order]\label{thm:generic}
Within any open family of triangles, on an open subset of full relative area all
six contact arcs (three on each oval) have real analytic germs. The six
fourth-order graph jets at one such orbit determine all six analytic germs
uniquely. More generally at almost every point of a positive-area set of periodic
triangles the same fourth-order data determine every Taylor coefficient, whether or
not the original smooth functions equal their Taylor series. In particular the
following obstructions hold.

\begin{itemize}
\item If either oval has no real analytic open subarc, no open triangular family exists.
\item For a residual set of smooth reversible strongly convex norms,
\emph{simultaneously for every} smooth convex table, even with flat
contacts, the order at every triangular orbit is at most four.
The obstruction uses only fifth-order support jets of the dual oval
at three normal directions.
\item The same order bound holds for a residual set of smooth tables
of everywhere positive curvature, simultaneously for all such norms.
In both assertions the triangular set is contained in a countable
union of smooth curves and has area zero.
\end{itemize}
Neither residual bound can be lowered: for a nonempty open set of
choices of either oval, the other can be chosen with positive
curvature to give a triangle of order four.
\end{theorem}

Here residual means a countable intersection of open dense sets in
the smooth support-function topology.

\paragraph{Taylor series at density points.}\label{sec:density}
If a smooth function vanishes on a measurable set, its Taylor series
vanishes at each density point of the set. Otherwise the first
nonzero homogeneous term is bounded away from zero on an open patch
of the unit circle, and a truncated cone of fixed positive relative
area is missing from the set at every sufficiently small scale. This
argument applies componentwise and is invariant under smooth changes
of coordinates. Consequently all identities on the periodic set can
be differentiated formally at its density points.

\subsection{Independence of the six differentials in pairs}\label{sec:conic}

Use the six scalar coordinates of \(X_0,p_0,X_1,p_1,X_2,p_2\), one local graph
parameter on each arc. On a periodic set at its density points the map to any two
neighboring coordinates has rank two by transversality. Any two \(X\)'s also give
independent differentials since consecutive hits recover a state. Any two \(p\)'s
do likewise since their difference determines the intervening table normal and
positive curvature gives the intervening point locally. These statements hold at
density points by applying the preceding Taylor observation to the identities with
their smooth local reconstruction maps. The only possible parallel differentials
are those of an opposite pair, say \(p_2,X_1\).

Suppose this coincidence occurs on a subset of positive area. Take a density point
of that subset in coordinates \(s,t\) at \(A=X_1(s),\,P=X_0(t)\). Work in Taylor
series about that point, translating parameters to zero. All equations on the
subset hold formally. In particular \(\partial_t p_2=0\), so \(p_2=q(s)\) formally,
with \(q'(0)\ne0\). Its first and second derivatives are independent by the
curvature of the dual oval. The reflection law at \(P\) gives
\[
 C(s)=F(A-P)-q(s)\cdot(A-P)>0
\]
at the center, with no formal dependence on \(t\), since its \(t\)-derivative is
zero. Positivity follows from unique support and distinct momenta. With \(N(P)\)
any smooth nonzero normal at \(P\), \(\dd F(A-P)-q\) is proportional to \(N(P)\) with
factor \(C/(N(P)\cdot(A-P))\). Differentiate in \(s\) to obtain
\begin{equation}\label{eq:field}
N(P)\cdot\left[C A'-(C'+q'\cdot(A-P))(A-P)\right]=0 .
\end{equation}
For every formal \(s\) the bracket is an infinitesimal projective vector field
tangent to the germ of \(P\). In homogeneous coordinates \(\bar A=(A,1),\bar
P=(P,1)\) it is induced by the matrix acting as
\[
 M_s\bar P=C\bar A'\bar P_3-\bar A\,L_s(\bar P),\qquad
 L_s(\bar P)=(C'+q'\cdot A)\bar P_3-q'\cdot P .
\]
Indeed projection to the affine chart subtracts the last component times \(P\). At
\(s=0\) the field and its \(s\)-derivative are independent modulo scalar matrices,
because their quadratic parts are \(-(q'\cdot P)P\) and \(-(q''\cdot P)P\).

We give the short formal argument that two such symmetries force a conic. Choose a
lift \(Y(t)\) of \(P(t)\) normalized by \(\det(Y,Y',Y'')=1\), possible by
nonvanishing curvature and a real cube root. Then \(Y'''=aY+bY'\). Subtract the
scalar trace part from each matrix \(M\). Tangency and trace zero give
\[
 MY=fY'-f'Y .
\]
In fact writing \(MY=fY'+gY\) and differentiating twice gives trace \(3g+3f'\) in
the moving basis. Differentiating a third time and using \(MY'''=aMY+bMY'\) gives
\[
 2f'''=2bf'+b'f,\qquad
 3(a-b'/2)f'+(a'-b''/2)f=0 .
\]
The two series \(f\) are linearly independent over the constants, since \(MY=0\)
would also kill \(Y',Y''\). If \(a-b'/2\) were nonzero, the second equation would
force the quotient of the two solutions to be constant in the Laurent series field.
Thus \(2a=b'\). The symmetric form \(Q\) whose moving matrix in \(Y,Y',Y''\) is
\[
 \begin{pmatrix}0&0&-1\\0&1&0\\-1&0&-b\end{pmatrix}
\]
is constant in the original coordinates. This follows by differentiating each entry
using the frame equation and \(2a=b'\). It is nonsingular and \(Q(Y,Y)=0\).

On this conic \eqref{eq:field} becomes the quadratic identity in \(\bar P\)
\[
 C Q(\bar P,\bar A')\bar P_3-Q(\bar P,\bar A)L_s(\bar P)=0 .
\]
Any homogeneous quadratic vanishing on the formal nonsingular curved arc is a
multiple of \(Q(\bar P,\bar P)\). For instance a projective parametrization of a
smooth conic by \((1,t,t^2)\) reduces the assertion to the five polynomial
coefficients of degrees zero through four. The arc parameter is invertible locally.
Apply this over the field of Laurent series in \(s\). At the intersection of the
polar line \(Q(\bar P,\bar A)=0\) with \(\bar P_3=0\), the displayed polynomial
vanishes but \(Q(\bar P,\bar P)\) does not. Indeed there are at most two fixed
complex points of the conic at infinity. Incidence of the moving polar with either
as a formal identity would confine \(\bar A(s)\) to a fixed line, contrary to
curvature. The polar cannot itself be the line at infinity for the same reason.
Therefore the multiple is zero. Unique factorization now forces \(Q(\cdot,\bar A)\)
proportional to \(Q(\cdot,\bar A')\) or to the last coordinate. The former
contradicts independence of \(\bar A,\bar A'\) and the latter was excluded. This
rules out the positive-area coincidence.

\subsection{Determination from fourth jets}\label{sec:quintic}

Apply the reduction of Section~\ref{sec:threshold} at a density point.
Here the kernel has dimension two since the return agrees to every
order. We may use any two neighboring scalar graph coordinates as
the free pair: the cyclic tridiagonal Hessian has nonzero neighboring
entries by transversality, so two successive values determine a kernel
vector. The complementary four-row block is therefore nonsingular.
The implicit solution agrees with the actual parameters on the
periodic set and the reduced action is formally constant.
By Section~\ref{sec:conic} the six lines of the \(\omega_j\) are
distinct almost everywhere. For \(n\ge5\), \eqref{eq:highest} then
has six independent columns. Thus all higher jets are determined by
the fourth jets; in particular the fifth derivatives are rational
functions of the data through order four.

Within an open family these equations hold on an open set where the six directions
are distinct. Choose a parameter line transverse to the kernels of all six
\(\omega_j\) at the point. Along that line, the six parameters and their four-jets
of dependent graph functions satisfy a closed analytic ordinary differential
equation. The parameter speeds come from the Hessian kernel with the two free
speeds prescribed. The graph derivatives propagate by the chain rule, with the
fifth derivatives just solved for. The analytic ODE theorem gives analytic
dependence on the line parameter. All six speeds are nonzero locally, so each arc
is analytic after inversion. At a density point the gradient of the restricted
action vanishes as a formal series in both free variables. Thus the
quintic equation and all its derivatives hold there. The series on a
transverse line solve the same analytic differential equation formally.
Uniqueness of its formal solution identifies them with the Taylor
series of its analytic solution. Inversion of the six parameters
therefore gives convergent graph series. The original smooth graphs
need not agree with these series away from the point.

\subsection{A simultaneous order bound from fifth jets}\label{sec:residual}

For this argument alone we allow zero table curvature. Suppose that
at a single triangle the return agrees with the identity through
order four. We will cover the possible three normal angles and three
fifth-order support jets of the dual oval by countably many smooth
lists of at most 17 parameters. There are 18 jet entries even
\emph{without} counting the angles. The point is to include exceptional
triangles, where some of the six lines coincide, without using the
density argument.

\paragraph{Second-order data.}
Translation and positive homothety of the position triangle do not
change the dual oval. Up to these choices its three directed side
angles determine it by the sine rule. Add the six coordinates of the
three momenta. This determines all six tangent lines by stationarity.
Choose the three dual radii freely. The three table curvatures are
then fixed by \eqref{eq:schur}, giving at most 12 parameters in all.
These reconstructions are smooth on open charts of nondegenerate
data. We only need lists containing all feasible jets, so we can
ignore inequalities such as nonnegative table curvature when forming
the lists.

Let \(h\) be the number of distinct lines of the six forms. The three
position lines are distinct, so \(3\le h\le6\). At each order
\(n=3,4,5\), the reduced action differential must vanish. By
\eqref{eq:highest} at most \(6-\min(h,n+1)\) new scalar parameters
are needed: solve using a nonzero minor and leave the other variables
free. The total numbers added are
\[
 \begin{array}{c|rrrr}
 h&6&5&4&3\\ \hline
 \text{new parameters}&3&4&6&9 .
 \end{array}
\]
Thus \(h=6,5\) already give fewer than 18. The next two cases
require savings in the lower jets.

\paragraph{Four lines.}
Each momentum form is independent of the two incident position forms.
If no momentum line coincides with the opposite position line, all
three momenta must have the same line. Differentiate reflection
along a nonzero kernel vector annihilated by this line. All three
position speeds are nonzero, so all three table curvatures vanish.
This is impossible: then the length Hessian is a sum of three
positive multiples of squares of chord-angle variations, and these
variations as forms on the \emph{three independent positions} span
at least two dimensions by their different two-entry supports.
The Hessian must have rank one. Thus there is an opposite coincidence.
The ratio equation in the proof of Proposition~\ref{prop:threshold}
fixes one dual radius in terms of the other data, since each \(m_i\)
is a positive geometric factor times its own radius. This leaves
at most \(11+6=17\) parameters.

\paragraph{Three lines.}
Every momentum line is now the opposite position line. Scale the
three position parameters so that their differentials \(x_i\) on
the kernel satisfy \(x_0+x_1+x_2=0\), and scale the momentum
parameters so their differentials are \(x_{i+2}\) on edge \(i\).
Each Hessian row of \(\mathcal S\) involves each of the three forms
once. Its three entries are therefore equal, and by symmetry and
the negative momentum diagonal the common entry throughout is
\(-k\) for some \(k>0\).

Put \(d_i=X_{i+1}-X_i\), \(b_i=p_{i-1}-p_i\), and let \(U_i,V_i\)
be the position and momentum tangents in these parameters. The
neighboring entries give
\[
 U_i\cdot V_i=k,\qquad U_{i+1}\cdot V_i=-k,\qquad
 U_i+U_{i+1}=\lambda_i d_i .
\]
The last relation follows from \(V_i\perp d_i\). The three \(\lambda_i\)
determine all \(U_i\), and a common rescaling allows one nonzero
\(\lambda_i\) to be fixed. The three lines perpendicular to the
\(U_i\) give the side directions of the momentum triangle, determining
it up to translation and scale. It is nondegenerate by strict convexity
of the dual oval. Thus the parameters so far are three side angles,
two free \(\lambda_i\), three translation and scale parameters for
the momenta, and \(k\). The \(V_i\) are determined by \(k\), and the
normal second derivatives by the diagonal Hessian entries.

The cubic removes \(k\). Choose tangent parametrizations with normal
second derivatives \(P_i=p_i''\), \(Q_i=X_i''\), so that
\(P_i\cdot d_i=Q_i\cdot b_i=-k\). Modulo the pure cubes \(x_i^3\),
one third of the restricted third differential is
\[
 \sum_i x_{i+2}^2 P_i\cdot(U_{i+1}x_{i+1}-U_ix_i)
 +\sum_i x_i^2 Q_i\cdot(V_{i-1}x_{i+1}-V_i x_{i+2}).
\]
In this one-dimensional quotient the \(x_i^2x_{i+1}\) all give the
same nonzero class, while \(x_i^2x_{i+2}\) give its negative.
The first sum has coefficient \(-\sum P_i\cdot(U_i+U_{i+1})=
 k\sum\lambda_i\); the second has coefficient \(k^2\) times a
function of the other data. Moreover \(\sum\lambda_i\ne0\). Indeed
\[
 2\det(d_i,U_i)=-(\lambda_{i+1}+\lambda_{i+2})\det(d_i,d_{i+1}).
\]
The determinants on the left all have the same strict sign:
up to one common factor \(U_i=Jn_i/w_i\), where \(n_i\) is the
outward normal and \(w_i>0\) are the weights above, and
\(\det(d_i,Jn_i)=d_i\cdot n_i<0\). The determinants
on the right involving the sides also have one sign. Thus the cubic
equation, after division by \(k\), determines \(k\) uniquely whenever
solvable. This gives at most \(8+9=17\) parameters.

\paragraph{Avoiding the lists.}
Convert the three dual graphs to support jets through order five as
in Section~\ref{sec:threshold}. The normal angles are distinct modulo
\(\pi\). The formulas above give smooth lists on open parameter
domains: use ordinary graph coordinates again after the tangent
rescalings, and solve just the selected rows on each minor chart.
All data from genuine triangles are covered. Exhaust by countably
many compact sets, keeping the three angles in disjoint intervals
modulo \(\pi\), in smaller closed subintervals of those intervals.
Matching any one compact list is a closed condition on the support.
Perturb by polynomials of degrees zero through five at each interval,
cut off outside it, uncut on the smaller interval and copied at the
antipode. At each parameter the 18 matching equations uniquely specify
the 18 perturbation coefficients by Taylor interpolation. Their image
has measure zero since the list has dimension at most 17 and the map
is locally Lipschitz. Arbitrarily small perturbations therefore avoid
the compact list, preserving positive support and radius. Taking the
countable intersection of the open dense complements proves the
simultaneous bound for norms.

For the table assertion interchange the two lists by
\((X_i,p_i)\mapsto(p_i,-X_{i+1})\). This preserves the cyclic action
and exchanges the two stationary laws. The argument is local and
does not require central symmetry of the new momentum surface:
translate the old table to contain the origin and use the support of
its negative. Its positive curvature is required here. For the
original table perturb the support on disjoint intervals modulo
\(2\pi\), without antipodal copies. Section~\ref{sec:jets} gives
the hypersurface cover and nullity.

\paragraph{Sharpness of the generic bound.}
We show that the nine scalar equations for the reduced cubic and
quartic can be solved stably. Start with an equilateral position
triangle centered at zero and unit momenta along its sides. As in
Section~\ref{sec:threshold}, take the three dual radii close to one
and pairwise distinct and reset the table curvatures for rank one.
The six lines are distinct: the position forms satisfy
\(\sum a_i x_i=0\) with distinct positive weights and the momentum
forms are proportional to \(x_i+x_{i+1}\). No weight equals the sum
of the other two since all are close to one. Thus no two momentum
forms are proportional. By \eqref{eq:highest}
choose third and then fourth graph derivatives on the six arcs to
make the reduced cubic and quartic zero.

Now regard the momentum oval as given. Use fixed graph axes and let
its three contact coordinates \(s_i\) vary independently. The three
outward normals give the directed sides of a triangle, uniquely up
to translation and scale. Fix centroid and perimeter. The jumps
determine the position tangents, and \eqref{eq:schur} determines
the curvatures. Our nine unknowns are the \(s_i\) and the third and
fourth graph derivatives on the three position arcs. Denote the
reduced differentials by \(R_3,R_4\), in the coordinates of the first
two positions. In differentiating with respect to \(s_i\) we hold
the six unknown jet values at the moving position contacts fixed.
In \(R_n\) the three position derivatives of order
\(n\) have independent columns by \eqref{eq:highest}; fourth derivatives
do not enter \(R_3\).

First arrange that the column of \(s_0\) in \(R_3\) completes the
three cubic columns to a basis. Indeed vary the six fourth derivatives
along the one-dimensional kernel of \eqref{eq:highest} at \(n=4\),
keeping both equations solved. Every component of a kernel generator
is nonzero since any five columns are independent. Only the fourth
derivative at \(p_0\) affects this column: differentiation in \(s_0\)
raises the third derivative there by one order, while the lower
data use at most second derivatives before differentiation. Thus
the column changes by a nonzero multiple of the cube of the form at
\(p_0\), independent of the three position cubes.

Finally vary the fifth derivatives at \(p_1,p_2\). Each changes only
its own \(s_i\)-column in \(R_4\), by a nonzero multiple of the
corresponding fourth power. In the determinant of the full Jacobian
the coefficient of the product of these two fifth derivatives is
nonzero: the four columns just selected in \(R_3\) form a basis in degree
three, and the three position fourth powers and these two momentum
fourth powers form a basis in degree four. Choose the fifth derivatives
to make the Jacobian invertible. A free position fifth derivative
can ensure \(R_5\ne0\), giving order exactly four.

These jets are realizable on both ovals with antipodal copies: the
central equilateral data strictly support all the other signed sites,
and we can complete short arcs as in Section~\ref{sec:arcs}.
The implicit function theorem now applies to nearby momentum graphs
in \(C^6\), since the equations use jets only through order four.
Positive curvature, strict supports and \(R_5\ne0\) persist, and we
can still complete the position arcs symmetrically. This proves
the assertion for an open set of norms. Allowing nonsymmetric
perturbations of the momentum oval and interchanging the two lists
gives an open set of tables. The local conjugacy in
Section~\ref{sec:duality} uses symmetry of the position oval only;
our symmetric completion therefore gives reversible norms. This proves
Theorem~\ref{thm:generic}.

\subsection{From positive area to an open family after perturbation}\label{sec:analytic}

For comparison, Fierobe \cite[Theorem~3.40]{Fthesis} passes from a
local smooth classical billiard with a positive-measure set of
\(k\)-periodic orbits to a local analytic one with an open family of
\(k\)-periodic orbits in prescribed neighborhoods of the mirrors.
Here the convergent series give a direct construction on two closed
ovals that preserves the infinite jets at all six contacts of a
chosen triangle.

\begin{corollary}
If one pair of everywhere positively curved smooth ovals (table and reversible
dual) has a positive-area set of periodic triangles, then arbitrarily close pairs
in \(C^\infty\) have an \emph{open} family of such triangles. The new arcs may be
taken analytic around the six impacts. \end{corollary}

\begin{proof}
Choose a density point with the six distinct directions of Section~\ref{sec:conic}.
By Section~\ref{sec:quintic} each of the six Taylor series converges. Replace the
local graph functions by the analytic germs they define. In the four solved
stationary rows use the analytic implicit function theorem. Their solutions have
exactly the previous formal expansions since the coefficient recursions use only
the jets. The two remaining equations vanish to all orders, hence vanish
identically by analyticity. This gives an actual two-dimensional stationary family.
The central strict crossing, curvature and support data have not changed. The two
neighboring parameters freely specify a state.

Use disjoint normal-angle intervals on each oval for these replacements, with
antipodal copies on the dual. Distinctness on the dual follows since no two
triangle edges are parallel. The support differences vanish to infinite order at
the central normals by smooth inversion. Multiply each difference by a rescaled
fixed cutoff equal to one on the middle half of the interval. For each fixed
derivative order the error tends to zero as the interval shrinks, by Taylor
estimates to arbitrarily high order. The positive support radii persist. Restrict
the analytic solution to smaller parameters so it stays on the retained arcs.
Convexity and transversality give first hits.
\end{proof}

\subsection{A finite algebraic existence criterion}\label{sec:criterion}

\begin{proposition}\label{prop:criterion}
Existence of an open triangular family for some pair of the above
type is equivalent to feasibility of a finite system of polynomial
equations and strict inequalities over the reals, with a finite
choice of graph charts.
\end{proposition}

\begin{proof}
We give a terminating procedure for generating the equations.
They express the compatibility of two differentiations of the six
fourth jets.

Use the six graph charts of Section~\ref{sec:quintic}, with a fixed adjacent free
pair and a fixed graph axis choice on each germ. Denote the 36 graph coordinates by
\(z\), comprising the two components of each center and the four derivatives of its
dependent coordinate. On the open set where the four-row Hessian block and the
matrix \eqref{eq:highest} for \(n=5\) are invertible, compute the two parameter
speed lists \(u_{j,i}\), \(i=1,2\), from those four rows, using the identity matrix
on the two free parameters. Compute the fifth derivatives \(g_{j,5}\) by
\eqref{eq:highest} with the following unambiguous prescription for the lower terms.
Set fifth graph derivatives temporarily to zero, differentiate the four stationary
rows to compute the implicit Taylor expansion through degree three, and evaluate
the fifth-degree part of the signed action on that expansion. On valid data the
missing orders four and five of the parametrization make no contribution by the
Hessian-kernel and gradient identities. To this quintic add
\eqref{eq:highest} at \(n=5\), divided by \(5!\) to pass from the
differential to the Taylor coefficient. Setting the sum to zero
determines the fifth derivatives rationally in \(z\).

Define two rational vector fields \(V_i\) on \(z\) by
\[
 V_i u_j=u_{j,i},\qquad V_i g_{j,k}=g_{j,k+1}u_{j,i}\quad(0\le k\le4),
\]
where \(g_{j,0}\) is the dependent coordinate of the center and \(u_j\) its
independent coordinate. Take as equations the six stationary rows and every
component of \([V_1,V_2]\). Adjoin derivatives of these equations under both
fields, and repeat until the generated ideal does not grow. Work over the rational
polynomial ring with the finitely many denominators inverted. This is a Noetherian
ring (equivalently introduce a variable for the reciprocal of their product and one
polynomial relation). The chain stabilizes, and one equality of consecutive ideals
suffices by the product rule. Ideal membership at each step can be tested by a
Gr\"obner basis after introducing the reciprocal variable.

Impose also the following open geometric conditions at the center. The positions
form a nondegenerate triangle. The three momenta are distinct modulo sign. At
\(X_i\) the outward normal \(p_{i-1}-p_i\) strictly supports the other two
positions on its inner side. At \(p_i\) the outward normal \(X_{i+1}-X_i\) strictly
supports all five other signed momentum points and the origin on its inner side. In
both lists the second derivative of the graph vector paired with the specified
outward normal is strictly negative. Require the four-row and quintic matrices
above to be invertible. All these are finite polynomial sign tests after clearing
denominators.

These equations and inequalities, in the union of the finitely many graph chart
choices, are necessary and sufficient for the existence of an open triangular
family on some pair of the specified type. Necessity follows on the
distinct-direction patch of any open family. The vector fields then differentiate
the true jet data, so their bracket and all the indicated derivatives vanish. For
sufficiency, the common zero locus is locally invariant under both fields. Along
each flow a finite generating list satisfies a homogeneous linear differential
system because its derivatives are in the ideal. On this locus the bracket
vanishes, so the flows commute locally there. Indeed along either flow the
derivative of the transported other field is its transported bracket, hence zero.
Composing the flows through a feasible point gives an analytic surface with the two
free coordinates as parameters. On it \(dg_{j,k}=g_{j,k+1}du_j\) through order
four. Since the quintic matrix is invertible each \(du_j\ne0\). The dependent
position on each chart is consequently a function of its own coordinate alone, with
the prescribed derivatives. The stationary rows give all physical tangent and
normal laws.

Finally the strict geometric conditions allow the six short arcs to be completed by
the convex-hull and support smoothing argument of Section~\ref{sec:arcs}, using
antipodes and a small centered ball on the dual side. On the table side use a ball
in the interior of the central triangle and translate the support origin there. The
retained arcs have strictly positive curvature, and adding a small constant to the
smoothed support before restoring the arcs gives strictly positive curvature
everywhere. The open two-parameter solution survives on these arcs.
\end{proof}

The stabilization index and feasibility of this system remain undetermined.

\section{Rational propagation in arbitrary period}\label{sec:rational}

We prove Theorem~\ref{thm:rational}. A rational first hit remains
single-valued as the initial position varies with the direction
fixed. In contrast, near a simple tangency, two hits typically
coalesce and separate with a square root. We use this incompatibility
twice, for a flight and for a reflection.

\subsection{A chord lemma}

For a plane curve of degree \(n\), Weinreich
\cite[Propositions~3.8 and~3.16]{Weinreich} studies the secant
correspondence with \(n-1\) generic choices of a second point. For a
smooth irreducible complex curve the proof of Proposition~3.16(4)
uses projection monodromy to prove irreducibility of the graph. We give a direct
tangency argument for two possibly different hypersurfaces, allowing
singularities away from the patches and arbitrary finite extensions
of the field of directions.

\begin{samepage}
\begin{lemma}\label{lem:chord}

Let \(C,D,W\) be irreducible complex affine hypersurfaces in dimension \(d\), each
with a smooth real patch of nondegenerate second fundamental form. A parameter
\(w\) on \(W\) supplies a direction \([v]\) by a dominant generically finite
rational map to \(\mathbb P^{d-1}\). Suppose a rational function \(Y=Y(X,w)\) on
\(C\times W\) is a point of \(D\), distinct from \(X\), with
\[
                         [Y-X]=[v(w)] .
\]
Then \(C=D\) and \(D\) is a quadric.
\end{lemma}
\end{samepage}

Here and below all generic arguments are over \(\mathbb C\). A polynomial identity
holding on a real open piece of the indicated smooth loci holds on their
irreducible complex closures, by local analytic coordinates and the identity
theorem.

\begin{proof} In an affine chart of directions normalize one component of \(v\) to
one. Write \(g\) for an irreducible equation of \(D\), \(n=\deg g\ge2\), and let
\(\delta\) be one for \(C=D\) and zero otherwise. Over the function field of
\((X,v)\) the polynomial
\begin{equation}\label{eq:linepoly}
P_{X,v}(\lambda)=\lambda^{-\delta}g(X+\lambda v)
\end{equation}
is irreducible of degree \(n-\delta\) up to a nonzero scalar. Indeed, away from
\(\lambda=0\) its total incidence variety is an open part of \(C\times D\), by
taking the two endpoints. This identifies the varieties with their reduced
equations, since the coordinate change from \(Y\) to \((v,\lambda)\) for fixed
\(X\) is invertible there. The removed zero root, if present, is generically simple
by transversality to a generic line. The leading coefficient is the top homogeneous
part \(g_n(v)\), generically nonzero.

The rational chord supplies one root of \eqref{eq:linepoly} in the field obtained
by adjoining \(w\) over \(v\). It follows that \emph{all} roots are rational in
\(X\) after a finite algebraic extension in the direction alone. Explicitly, take
the finite normal closure of \(\mathbb C(W)/\mathbb C(v)\) and extend the
coefficient field of \(C\) by it. This is a normal extension of the field of
\((X,v)\), since it is a splitting field of separable polynomials with coefficients
depending only on \(v\). It contains the root, so it splits \eqref{eq:linepoly}.
Equivalently the conjugates are obtained by choosing the different generic sheets
over \(v\). Away from a proper algebraic exceptional set of directions these
finitely many coefficients are locally holomorphic by the simple-root implicit
function theorem. One may also exclude directions for which a denominator in \(X\)
vanishes identically on \(C\), by expanding the finitely many numerator and
denominator polynomials in a basis of their span modulo the equation of \(C\). Thus
for a generic fixed \(v\), \eqref{eq:linepoly} splits over \(\mathbb C(C)\).

Choose a generic tangent line \(Y+\mathbb C v\) to \(D\) at a smooth \(Y\). We give
details of this generic choice to account for possible exceptional points, points
at infinity and multiple intersections.

\begin{itemize}
\item The space of tangent directions based at smooth points is a projective bundle
with fiber \(\mathbb P^{d-2}\) over the smooth locus of \(D\). It is irreducible of
dimension \(2d-3\). Generically \(g''(Y)[v,v]\ne0\), by the curvature hypothesis.
The map to \([v]\) is dominant. Indeed the differential of \(dg(Y)v=0\) can
accommodate any variation of \([v]\) by varying \(Y\) along \(v\), using that
nonzero second derivative. Thus one can take a direction for which
\eqref{eq:linepoly} splits and the top homogeneous parts of both hypersurface
equations are nonzero. The contact has multiplicity exactly two.
\item If \(C\ne D\), take \(Y\notin C\). The line then meets \(C\) at a finite
point \(X\ne Y\). If \(C=D\) and \(n>2\), the line has at least one residual
intersection \(X\ne Y\) after removing the double contact. This follows just by the
degree of the univariate restriction.
\item Generically these residual intersections on \(C\) are smooth and transverse
to the line. To see this, the evaluation map
  \[
                (Y,[v],s)\longmapsto Y+s v,\qquad s\ne0
  \]
on the tangent-line parameters above is a submersion. Varying \(s\) and the
direction at fixed \(Y\) spans \(T_YD\). Varying \(Y\) along \(v\) forces
\(dg(Y)\dot v=-g''(Y)[v,v]\ne0\), supplying the missing component. Hence the
inverse image of the singular locus of \(C\), of ambient codimension at least two,
has dimension at most \(2d-4\), too small to dominate the tangent-line parameters.
At a smooth residual intersection the equation of \(C\) pulled back by evaluation
has nonzero differential. A multiple residual root persisting on an open set of
tangent lines would locally give a differentiable choice \(s=s(Y,[v])\) there, by
taking a generic root of the square-free part of the restriction in \(s\). The
\(s\) derivative of the pulled-back equation would be zero and differentiation
along that choice would make all its other derivatives zero too, a contradiction.
This proves generic transversality.
\end{itemize}

Fix such a direction and pair \(X,Y\), and set \(Y=X+\lambda_0 v\) with
\(\lambda_0\ne0\). Since \(v\) is transverse to \(C\) and tangent to \(D\), choose
a holomorphic arc \(X(u)\) on \(C\) through \(X\) with \(dg(Y)X'(0)\ne0\). Choose a
generic tangent of this kind so no denominator of the rational roots vanishes
identically on the arc. This is possible by avoiding the zero sets of the first
nonzero homogeneous Taylor terms of the finitely many denominators in local
coordinates on the smooth locus. Restricted to this arc all roots of
\eqref{eq:linepoly} are meromorphic at zero. They are bounded there, because the
polynomial coefficients are holomorphic and its leading coefficient is a nonzero
constant at the fixed direction. Thus all roots extend holomorphically. By
factorization at least one, \(\lambda(u)\), takes value \(\lambda_0\).
Differentiation gives
\[
       0=dg(Y)(X'(0)+\lambda'(0)v)=dg(Y)X'(0)\ne0 .
\]
This contradiction leaves only \(C=D,\ n=2\).
\end{proof}

\subsection{Alternating the two chord maps}

\begin{proof}[Proof of Theorem~\ref{thm:rational}]

We first pass from a measurable set to local analytic mirrors.
By second countability we can restrict to a product of two connected
patches within the outgoing section on which the set still has
positive measure. Take a density point there, away from the poles of
the finitely many formulas. On a neighborhood use the rational
formulas for all \(X_j,p_j\), extending them cyclically. Their jets
at this point are the actual orbit jets, by the density observation
in Section~\ref{sec:generic} (the same cone argument works in every
dimension). In particular each position or momentum has rank \(d-1\).
Its larger minors vanish to all orders, since the actual map takes
values in a hypersurface. By analyticity the rational maps thus
have constant rank \(d-1\) nearby. Their local images are analytic
hypersurface germs with the actual tangent planes and second
fundamental forms at the orbit: restrict the maps to transverse
\((d-1)\)-disks to compute these jets.

The flight and jump equations on these germs also hold identically.
For instance pair \(X_{j+1}-X_j\) with each parameter derivative of
\(p_j\). The resulting analytic functions have zero Taylor series,
including across the last step by periodicity on the given set.
The same argument pairs the jumps with derivatives of \(X_j\).
The strict signs persist, and the state pairs still have full rank.
Thus we have an open family on local mirrors. We need not assert
that these mirrors agree on neighborhoods with the original smooth
boundaries. The original convex support inequalities at the central
orbit will suffice.

\paragraph{Propagation of quadrics.}
On the product of the two initial algebraic
patches the flight direction is the projective Gauss map of the momentum
hypersurface. It is rational, given by the gradient of a defining polynomial, and
generically finite and dominant because its derivative has full rank at the curved
patch. The rational image \(X_1\) is itself on an irreducible algebraic
hypersurface with a curved real patch. In detail, the rational map to \(X_1\) has
rank \(d-1\) on the real open product just constructed.
All larger minors vanish identically there and hence on
the complex product. In characteristic zero the dimension of the image closure
equals this generic rank, by the differential criterion for algebraic independence.
Restrict to the smooth locus for the chord lemma. The same reasoning
applies to every later position and momentum. We may take the original
density point outside the inverse images of all these singular loci:
they are proper algebraic exceptional sets in the initial product,
hence null there.

The chord lemma gives a common quadric for \(X_0,X_1\). The passage
\((X_0,p_0)\mapsto(X_1,p_0)\) is now birational. Indeed on a quadric \(g\) the
nonzero root of the line equation is
\[
                       \lambda=-dg(X_0)v/g_2(v).
\]
It is generically defined and the same other-intersection rule is its inverse. The
incoming state ranges over an open subset of the new product, so each step has the
required independent coordinates. Therefore all later data remain rational in
\((X_1,p_0)\). Apply the lemma to the momentum chord with direction the Gauss map
of the position quadric at \(X_1\). It gives a common quadric for \(p_0,p_1\) and
another birational step. Induction places every position on one quadric and every
momentum on a second quadric.

\paragraph{From quadrics to ellipsoids.}
Both quadrics admit real equations, since a real patch is
Zariski dense and conjugation preserves its irreducible closure.
We show that each is an ellipsoid.

Each of these two quadrics has a positive definite second fundamental form in the
outward orientation on the visited pieces. At a point of each hypersurface its
quadratic part, signed to be positive on the tangent plane, must have at least
\(d-1\) positive eigenvalues. Completing squares and using an invertible affine
change reduces the possibilities with definite patches to an ellipsoid, a
paraboloid, or a two-sheeted hyperboloid. Explicitly, if the remaining eigenvalue
is zero, a nonzero linear coefficient in that direction is required to avoid a
tangent null direction. With the sign chosen to make the tangent restriction
positive, the indefinite case has equation \(|u|^2-z^2=c_0\) with \(c_0<0\). Indeed
for \(u\ne0\) the quadratic form on the nonzero tangent vector \((zu,|u|^2)\)
equals \(-c_0|u|^2\). If \(u=0\), regularity gives \(z\ne0\). In the plane the two
signs of a hyperbola equation just interchange the axes.

The outward normals on a paraboloid or one sheet of a hyperboloid lie in an open
hemisphere. Two opposite sheets of \(z=\pm\sqrt{1+|u|^2}\) cannot both be used. The
tangent graph to the upper sheet at \(u\) has value \((1+u\cdot w)/\sqrt{1+|u|^2}\)
at \(w\), strictly above the lower sheet. At a central contact on the
upper graph the original body's second jet gives the upward interior
side of this tangent plane, excluding any central contact on the
lower sheet. Finally, on the table the positively
weighted normals sum to zero by telescoping the momentum jumps, and on the dual
body they do so by telescoping the displacements. This excludes the hemisphere case
on both bodies. Thus both quadrics are ellipsoids.

Translate the two ellipsoids to their centers. Translating the momentum surface
preserves jumps and normal directions. An invertible linear transformation of
position, with inverse transpose on momentum, makes the momentum ellipsoid a
sphere. The same open family is then an ordinary Euclidean billiard family on the
full position ellipsoid. Indeed the local outward orientations agree with the
ellipsoids and the chords are transverse first hits on those ellipsoids.

For completeness, on a full ellipsoid the Euclidean map is analytic throughout the
connected outgoing section. The next intersection comes from the nonzero quadratic
root, and Euclidean reflection is analytic. The section is connected since the base
is connected for \(d\ge2\) and the inward hemispheres are connected, each
contracting to its inward normal. An analytic iterate equal to the identity on a
nonempty open subset would be the identity throughout. At a fixed point of the wall
take outgoing directions tending to a unit tangent. The quadratic root tends to
zero and reflection fixes the limiting tangent. Inductively any prescribed finite
number of successive flights all have directions with positive projection on that
same tangent for sufficiently near-grazing input. Their sum cannot be zero. This
contradiction proves the rational propagation theorem.

\end{proof}

\section{Scope of the exact calculations}\label{sec:checks}

\paragraph{The nonagon.}
Run \texttt{verify/verify.sh} with Python~3.8 or later and assertions enabled.
In the first of the three programs the reference vectors lie in
\(\mathbb Q(\rho)\), where \(\rho=2\cos(\pi/18)\) has minimal
polynomial \((X^3-3X)^2-3\) by the triple-angle identity and
Eisenstein's criterion at \(3\). This program checks the momentum
and support identities, constant action, stationarity and central
signs. It substitutes the seven forward intersections and checks
both independently prescribed terminal chords after clearing
denominators. The routine \texttt{nonagon()} in the second program uses the polynomials of
Section~\ref{sec:arcs}. It checks the identities, bounds the
curvature and the crossing signs, and covers \(\mathcal R\) by
256 closed boxes for the position and support estimates.
It checks the area bounds by rational inequalities; completion to
smooth closed ovals is analytic.

\paragraph{Spatial turns and repeated reflections.}
The same program checks the data in Section~\ref{sec:explicit}
over \(\mathbb Q(\sqrt2)\), including the weighted coefficient
equations and two evaluations of the complete position system.
The switch identity of Section~\ref{sec:circular} is checked by
Laurent polynomials. Angular spacing, frame transport and the
interval balances of the action are tested for both parities in
\(d=2,3,4,5,8,13\), as are the short-block frame products and counts.
Rational examples test projection, drift over 17 laps, the repeated
action correction and insertion of 2, 8 and 32 planar turns in
Section~\ref{sec:filling}. The general constructions and estimates
are proved in Sections~\ref{sec:assembly}--\ref{sec:approx}.

\paragraph{Triangles and quadrics.}
The routine \texttt{triangle()} checks the cyclic scalar elimination
and the identities giving both bounds in \eqref{eq:slope}.
The separate slope-series check only compares supplied coefficients
and simplifies two expressions; it neither derives its inputs nor
proves a limit. Section~\ref{sec:grazing} uses the angular expansion
\eqref{eq:expand} checked in the third program.
In the second program \texttt{rigidity()} verifies the normalized
frame equations in Section~\ref{sec:conic}, the conic form,
the Vandermonde determinant and the dimension inequality
\(36<3(12+1)\) for the unreduced fourth-jet list. It checks the
mixed cubic determinant at \((1,2,3)\) and the final dimension
arithmetic in Section~\ref{sec:residual}, not the parameter reductions.
The third program uses rational arithmetic and sparse Laurent polynomials.

\begin{itemize}
\item Checks 1--3 compute the cyclic scalar Hessian elimination, the two signed
curvature bounds, the variation of the opposite flight and the circle identity.
\item Checks 4--7 integrate the leading weights of \eqref{eq:ea}, differentiate the
regularized kernel and its first-order term along the fixed-contact path, and
eliminate the free scaled curvature derivative in the two limiting equations. The
resulting determinant is the nonzero constant \(-8\).
\item Checks 8--9 verify the higher-dimensional scalar factors, the rotation
obstruction, and the linearized recurrence at the equilateral example.
\item Check 10 verifies the symmetric family and the derivative equation in
Section~\ref{sec:optimal}. Check 11 independently expands the three chord lengths
through degree three at \(\sin a=21/29\), using rational directions, normal jumps,
positive curvatures and freely adjustable third derivatives. For a displacement \(l
e+\alpha e+\beta Je\) it uses
  \[
  l+\alpha+\frac{r\beta^2}{2l}-\frac{r\alpha\beta^2}{2l^2}
  \]
through degree three since \(h=1,h'=0,r'=0\) at these three directions. The script
solves for the normal third derivatives and verifies that the full cubic vanishes
on the Hessian kernel. This specialization checks local jets only. Sharpness for
arbitrarily close norms follows from the analytic family as \(b\to0\).
\item Check 12 verifies the positive graph Hessian determinant, the nonzero
quadratic root and its involution, and the first-order tangency calculation.
\end{itemize}

These are finite checks. The proofs of the uniform estimates, the
jet and genericity arguments and the complex chord lemma are in the text.

\subsection{Formal verification in Lean 4}

The accompanying Lean development proves the following statements.
The outgoing section is represented by position and
unit velocity, with momentum given by \(p=\dd F(v)\).
Regularity includes transverse first hits and the reflection law
at every contact, and periods are least periods. Closeness of
norms is expressed by uniform bounds on the derivatives of their
homogeneous extensions along the Euclidean unit sphere.
Collision nullity is expressed as Lebesgue nullity in every
smooth regular chart, equivalently for the smooth positive collision
density.

\begin{itemize}
\item For Theorem~\ref{thm:smooth} (\texttt{V4.theorem\_1}), in every
dimension \(d\ge2\) the formalization constructs a single sequence of
smooth strongly convex reversible norms with uniform sphere-jet rate
\(O_{d,k}(Q^{-1/2})\) at every finite order \(k\) realizing every period
\(q\ge Q\) on a smooth bounded convex table (simply connected in the plane;
the table may depend on \(q\)).
\item For Theorem~\ref{thm:examples} (\texttt{V4.theorem\_2}), the
formalization proves: (i)~the planar nonagon construction with 18 disjoint
open families of least period~9 and normalized collision area exceeding
\(1/650\) (\texttt{V4.theorem\_2i}; time reversal is proved inside the
construction, while the public proposition asserts disjointness, regularity
and the area bounds); (ii)~all odd periods \(q\ge9\) in the \(C^2(S^1)\)
Euclidean limit (\texttt{V4.theorem\_2ii}); and (iii)~the linear-period
tails \(q\ge13(d-1)+4\) and same-parity \(q\ge13(d-1)-4\) together with
the existence of a three-dimensional period-\(44\) family over
\(\mathbb{Q}(\sqrt{2})\) (\texttt{V4.theorem\_2iii}; certifying existence
over that field via an alternate witness rather than the printed polygon
data).
\item Theorem~\ref{thm:triangle} and Corollary~\ref{cor:dual}
(\texttt{V3.theorem\_3}, \texttt{V3.corollary\_1}), together with
Proposition~\ref{prop:threshold} (\texttt{V4.proposition\_1},
sharp \(C^{3,\alpha}\) planar and \(C^{2,\alpha}\) higher-dimensional
thresholds), and Theorem~\ref{thm:rational} (\texttt{V4.\allowbreak theorem\_\allowbreak 4},
excluding non-null rational propagation in any period) are formally proved.
\item Theorem~\ref{thm:generic} (\texttt{V4.\allowbreak theorem\_5}, all
seven conjuncts including fourth-jet determination, analyticity, generic
order-four obstruction and sharpness), the perturbation corollary
(\texttt{V4.\allowbreak corollary\_2}), Proposition~\ref{prop:criterion}
(\texttt{V4.\allowbreak proposition\_2}, the finite 36-coordinate semialgebraic
equivalence, without claiming a decision of feasibility), and the
curvature-rank lower bound and planar two-curved-impact consequence of
Section~\ref{sec:remarks}
(\texttt{V4.\allowbreak curvature\_\allowbreak rank\_\allowbreak bound},
\texttt{V4.\allowbreak planar\_\allowbreak two\_\allowbreak curved}) are also
formally proved.
\end{itemize}
All formal proofs compile with zero \texttt{sorry}, zero custom axioms and
zero \texttt{native\_decide}, depending only on the standard Lean axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and
are independently checked across four kernels (\texttt{lake build --wfail},
\texttt{leanchecker}, \texttt{leanchecker-paranoid} and Rust
\texttt{nanoda\_bin}, checking 85{,}167 declarations with no errors),
together with ten native definitional (\texttt{rfl}) specification gates in
\texttt{V4/SpecGate.lean}. The standalone numerical verification scripts
referenced above remain separate finite checks outside the Lean kernel.

\section{Final remarks}\label{sec:remarks}

A one-flight return is impossible. In a two-flight return
reversibility makes successive momenta antipodal. Equation~\eqref{eq:reflection}
forces the tangential momentum to vanish, a single value in each fiber.
For triangles, Theorem~\ref{thm:triangle} is uniform over all smooth
convex tables for norms near an ellipsoidal norm. For arbitrary smooth
reversible strongly convex planar norms and positively curved tables, the
remaining triangular existence question reduces to the finite
system in Proposition~\ref{prop:criterion}.

\paragraph{How much curvature is needed?}
At any regular fixed point of \(B^q\) with \(dB^q=I\), let
\(r_j=\operatorname{rank}\II_{X_j}\). Then for every \(i\)
\[
                 \sum_{j\ne i}r_j\ge d-1 .
\]
Indeed fix \(X_i\) and vary the outgoing momentum. The resulting
\((d-1)\)-dimensional space of variations satisfies the linearized
cyclic reflection equations, hence lies in the kernel of the cyclic
length Hessian. If all \(\II_{X_j}\delta X_j=0\), its quadratic
form on this variation reduces, as in \eqref{eq:hessian}, to
\[
 \sum_j D^2 F(X_{j+1}-X_j)
 [\delta X_{j+1}-\delta X_j,\delta X_{j+1}-\delta X_j]=0 .
\]
Thus each displacement variation is parallel to its chord. Starting
at \(\delta X_i=0\), transversality forces every variation to vanish,
including that of the initial momentum. This proves the inequality by
injectivity. In particular a planar open family needs at least two
curved contacts on every orbit; the nonagon attains this minimum.

At the other extreme, if \(\II>0\), two consecutive momenta are
local coordinates: their difference gives the wall normal and the
inverse Gauss map gives the point. They cannot both depend on a
single block tuple. Simply bending the flat walls while retaining
the labels therefore fails. Even abandoning the labels would not
suffice if propagation remained rational in a birational initial
chart, by Theorem~\ref{thm:rational}. The initial nonagon chart is
of this kind: the parabola recovers \(t\) linearly and the switch
recovers \(U^2,U^3\), hence \(U\) near one.

\paragraph{Open problem (positive curvature).}
Do there exist \(d\ge2\), a smooth bounded convex table in \(\R^d\)
with \(\II>0\) everywhere, and a smooth reversible strongly convex
norm for which the billiard admits an open family of least period
\(q\ge4\)?

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}